\documentclass[11pt]{amsart}
\pdfoutput=1

\usepackage[usenames,dvipsnames]{xcolor}   %

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}

\usepackage[letterpaper,margin=1in]{geometry}

\usepackage{lmodern}
\usepackage{microtype}
\usepackage{etoolbox}                 %
\usepackage{lettrine}

\usepackage{mathtools}
\usepackage{amsmath,amssymb,amsfonts,amsxtra,bm}
\usepackage{amsthm}
\usepackage{mathrsfs}
\usepackage{latexsym}
\usepackage{nicefrac}       %

\usepackage{booktabs}
\usepackage{makecell,multirow}       %
\usepackage{colortbl}
\usepackage{graphicx}
\usepackage{epstopdf}
\usepackage{float}
\floatstyle{plaintop}
\restylefloat{table}
\usepackage{footnote, tablefootnote}

\usepackage{enumitem}
\usepackage{algorithm}
\usepackage{algorithmic}
\usepackage{comment}
\usepackage{xspace}
\usepackage{url}
\usepackage[most]{tcolorbox}

\usepackage[round]{natbib}

\usepackage{hyperref}

\numberwithin{equation}{section}

\makeatletter

\definecolor{darkblue}{rgb}{0.0,0.0,0.65}
\definecolor{darkred}{rgb}{0.68,0.05,0.0}
\definecolor{darkgreen}{rgb}{0.0,0.29,0.29}
\definecolor{darkpurple}{rgb}{0.47,0.09,0.29}

\patchcmd{\section}{\scshape}{\fontfamily{ppl}\bfseries\scshape\selectfont}{}{%
  \PackageWarning{aiproofs}{Could not bold the section font; amsart may have changed}}

\newcommand{\aiauthor}{%
  \author[Suvrit Sra]{Suvrit Sra\textsuperscript{\normalfont*}}%
  \thanks{*\,TU Munich, Dept.~of Mathematics, School of CIT; Garching, Germany.
    Email: \texttt{s.sra@tum.de}.}}

\makeatother

\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=red!65!black}
\setlist{nosep,leftmargin=*}

\newenvironment{aiusage}{\section*{AI usage}}{}

\newcommand{\aiacknowledgements}[1][]{%
  \section*{Acknowledgements}
  \if\relax\detokenize{#1}\relax\else #1\ \fi
  The author (SS) thanks the Alexander von Humboldt (AvH) Foundation for
  their generous support via a Humboldt Professorship in AI.%
}

\newcommand{\E}{\mathbb{E}}

\newcommand{\nlsum}{\sum\nolimits}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{conj}[theorem]{Conjecture}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corr}[theorem]{Corollary}

\theoremstyle{definition}

\definecolor{cdarkred}{RGB}{180,70,30} %
\definecolor{cdarkgreen}{RGB}{0,130,0} %
\definecolor{azure}{RGB}{240,255,255}
\definecolor{cmidgreen}{RGB}{201,219,216}
\definecolor{clightgreen}{RGB}{200,255,200}
\definecolor{clightgray}{RGB}{240,240,240}
\definecolor{cmygreen}{RGB}{10,120,0}
\definecolor{cmyblue}{RGB}{50,50,255}
\definecolor{sblue}{RGB}{100,100,255}
\definecolor{cmypurple}{RGB}{150,50,180}
\definecolor{cmyred}{RGB}{238, 64,  0}
\definecolor{cdarkblue}{RGB}{30,75,170}
\definecolor{csharpred}{RGB}{255,0,0}

\tcbset{dashedrounded/.style={no borderline,borderline={0.5pt}{0pt}{dashed},arc=4pt}}
\tcbset{supporting/.style={colback=gray!8!white}}
\newtcolorbox{dashedbox}[1][]{
  before={\par\medskip\noindent},
  after={\par\medskip},
  colback=yellow!6!white,
  boxrule=0pt,
  enhanced jigsaw,
  top=2pt,
  left=2pt,
  right=2pt,
  bottom=0pt,
  dashedrounded,
  #1
}

\newtcbox{\tcbmathbox}[1][]{
  nobeforeafter,
  colback=yellow!30!white,
  boxrule=0pt,
  enhanced jigsaw,
  top=0pt,
  left=1pt,
  right=1pt,
  bottom=0pt,
  borderline horizontal={0.5pt}{0pt}{dashed},
  borderline vertical={0.5pt}{0pt}{dashed},
  #1
}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Sym}{Sym}
\newcommand{\Pp}{\mathbb P}
\newcommand{\R}{\mathbb R}\newcommand{\ind}{\mathbf1}
\newcommand{\cstar}{\kappa_*}
\theoremstyle{plain}\newtheorem*{theorem*}{Theorem}
\allowdisplaybreaks
\hypersetup{pdftitle={Beyond Small Balls: A Determinant Inequality for Functions of Matrix Gaussian Series},
pdfauthor={Suvrit Sra}}

\makeatletter
\newcommand{\preprintslink}[2]{%
  \thanks{First public release: #2, as v1 in the author's preprint repository,
    \url{https://github.com/suvrit/preprints/tree/main/preprints/#1}; every
    version is kept there with its timestamp.}}
\makeatother
\begin{document}
\title[Determinant inequality for matrix Gaussian series]{Beyond Small Balls: A Determinant Inequality for Functions of Matrix Gaussian Series}
\aiauthor
\begin{abstract}
  We prove a functional extension of Gaussian operator-norm small-ball inequalities.  Let
  $X=\sum_{i=1}^d g_iB_i$, where $g\sim N(0,I_d)$, the matrices $B_i\in\R^{d\times d}$ are symmetric,
  and $\sum_iB_i^2\preceq I_d$.  For every even log-concave $f\colon\R\to[0,\infty)$, we obtain
  $\E\det f(X)\ge(\E f(\kappa G))^d$ at dilation $\kappa=13/5$, where $G$ is standard Gaussian. The
  proof reduces each function to one small-ball estimate, obtained from matrix-weighted Poincar\'e
  inequalities, and controls the rest by averages over the spectrum. We give an equivalent entropy
  formulation. An explicit counterexample shows that no universal dilation below $\sqrt{\pi/2}$ can
  work; we conjecture that this value is optimal. %
\end{abstract}
\preprintslink{gsd}{19 October 2026}
\maketitle
\addtocontents{toc}{\protect\setcounter{tocdepth}{-1}}

\vspace*{-10pt}
\section{Introduction}\label{sec:introduction}
When working with random vectors, we often need to know how likely their norms are to be small. Small-ball inequalities answer precisely such a question; they estimate the probability that a random vector lies in a small norm ball around the origin. While this topic is classical for Gaussian vectors~\citep{li2001gaussian}, our interest stems from matrix Gaussian series, where small-ball inequalities were instrumental in resolving the matrix Spencer conjecture~\citep{akbas2026spencer}.

Concretely, say $X =\sum_{i=1}^d g_iB_i$ is a real symmetric matrix Gaussian series with variance
$V_X=\sum_iB_i^2\preceq I_d$, then a small-ball inequality is simply $\Pp(\|X\|\le C)\ge e^{-cd}$  for absolute constants $C$ and~$c$.
We extend these small-ball inequalities from the operator-norm ball to
functions.%

Let $f\colon\R\to[0,\infty)$. Define the expectation $\E\det f(X) :=\E\prod_j f(\lambda_j(X))$; it
equals the small-ball probability $\Pp(\|X\|\le C)$ when $f=\ind_{[-C,C]}$, the \emph{indicator} of the
interval $[-C,C]$. More generally, we assume $f$ is even and log-concave, and compare the
expectation $\E\det f(X)$ with the ``diagonal matrix'' benchmark $(\E f(G))^d$, where $G$ is a standard
Gaussian. When the coefficient matrices $B_i$ commute, this comparison succeeds: the eigenvalues of $X$
are linear functions of the Gaussian coefficients, and \v{S}id\'ak's
inequality~\citep{sidak1967rectangular} immediately gives $\E\det f(X)\ge(\E f(G))^d$
(Theorem~\ref{thm:commuting}).

\vskip4pt
\noindent\textbf{Challenges.} Without commutativity, the eigenvalues of $X$ need not be Gaussian, and the comparison with the benchmark can fail (already for a $2\times2$ series built from two Pauli matrices). We therefore ask
whether $X$ satisfies a weaker \emph{determinant inequality} against a \emph{dilated Gaussian}
$\kappa G$, with $\kappa$ independent of $d$ and $f$.  Because $f$ peaks at zero, this inequality says
that the spectrum of $X$ is no more spread out than $d$ independent $N(0,\kappa^2)$ variables, so we
seek the smallest such $\kappa$.

To address this determinant inequality, we must first overcome a more basic obstruction: determinants couple all eigenvalues through products, while moment and trace estimates control only averages. Jensen's inequality can help us by turning  bounds on the expected trace of $-\log f$ into bounds on the determinant, but this expectation is infinite whenever $f$ has zeros. We therefore use one small-ball estimate to bound the probability that the spectrum lies in an interval where $-\log f$ is finite, an \emph{averaged comparison} with the scalar Gaussian to control $-\log f$ there, and Gaussian correlation to combine the two. This strategy, with explicit constants, gives our main
result.

\begin{theorem*}[informal; Theorem~\ref{thm:main}] Let $X$ be as above.
  For every even log-concave $f\colon\R\to[0,\infty)$,
\[
 \E\det f(X)\ge\bigl(\E f(\kappa G)\bigr)^d,\qquad\text{with}\ \kappa=13/5.
\]
\end{theorem*}

The choice of $\kappa$ in the theorem is (up to minor fractions) the currently best known value. Matrices with anticommuting coefficients show that $\kappa=13/5$ cannot be lowered below $\cstar=\sqrt{\pi/2}$. This lower bound is approached only as the number of anticommuting coefficients
grows; with two of them, the two-Pauli series above needs only $2/\sqrt\pi$ for all even log-concave
functions and $\sqrt{2/\pi}$ for interval indicators. We conjecture that dilation $\cstar$ is the best possible in general (Conjecture~\ref{conj:optimal-gsd}).

\vskip4pt
\noindent\textbf{Main contributions of the paper}.
\begin{enumerate}[label=(\arabic*),leftmargin=2.4em,labelsep=0.5em,itemsep=1pt,topsep=2pt]
\item The determinant inequality at dilation $\kappa=13/5$. Its indicator case gives a hereditary
small-ball bound (Corollary~\ref{cor:hereditary}) for $m\le d$ contractions
at radius of order $\sqrt{m\log(4d/m)}$, improving the radius
$\sqrt m\,(1+\log(2d/m))^2$ of \citet[Theorem~1.3]{akbas2026spencer}. %
\item The comparison inequality
$\E\tr\psi(|X|)\le d\E\psi(\cstar|G|)$ for convex nondecreasing $\psi$
with $\psi(0)=0$ (Theorem~\ref{thm:sharp}). We also prove Conjecture~\ref{conj:optimal-gsd} for some special cases in Theorems~\ref{thm:endpoint} and \ref{thm:ellipsoid-endpoint}.
\item An entropy characterization of the determinant inequality, via the
Gibbs variational principle (Theorem~\ref{prop:entropy-gsd}). It reduces
to the averaged comparison at zero entropy, so the entropy quantifies
the gap between averages and determinants.
\end{enumerate}

\subsection{Related work}\label{sec:related}
For $d=1$, the determinant inequality at dilation $\kappa$ says that
$X$ is more peaked than $\kappa G$ in the sense of
\citet{birnbaum1948peakedness}. The Gaussian correlation inequality \citep{royen2014simple} enters the
proof of Theorem~\ref{thm:main}. We prove the small-ball estimate with
the matrix-weighted Poincar\'e criterion of
\citet[Lemma~2.3]{akbas2026spencer}, a convex-domain form of the
Brascamp--Lieb variance inequality \citep{brascamp1976extensions} for
matrix weights \citep{cordero2019matrix}.

With the shifted partial-coloring theorem of \citet{reis2023vector}
\citep[in the form of][Theorem~3.1]{dadush2022framework}, the hereditary bound of
Corollary~\ref{cor:hereditary} produces signs with small matrix
discrepancy, and hence another derivation of matrix Spencer
\citep{akbas2026spencer}. Gaussian-measure bounds for slices of the
discrepancy body had earlier given matrix Spencer up to
polylogarithmic rank \citep{bansal2023matrix}. For random signs in place of Gaussian coefficients, the Boolean
small-ball inequality of \citet{akbas2026bsb} bounds determinant-weighted
sign counts.

Theorem~\ref{prop:entropy-gsd} parallels the entropic dual of
forward--reverse Brascamp--Lieb (FRBL) inequalities
\citep[Theorem~1]{liu2018frbl}, with a comparison constraint on the average
spectrum in place of prescribed marginals. The Gaussian saturation
principle of \citet[Theorem~1.3]{courtade2021frbl} reduces linear FRBL
inequalities to Gaussian functions. It does not extend to the eigenvalue
maps here, since the two-Pauli series satisfies the determinant
inequality for every $f(x)=e^{-bx^2}$ at dilation one but fails it for
$f(x)=e^{-a|x|}$ with $a$ large (Theorem~\ref{thm:pauli} and
\eqref{eq:pauliasymptotics}).

\vspace*{-3pt}
\section{The determinant inequality for functions}\label{sec:universal}\label{sec:setup}
\vspace*{-3pt}
Let $B_1,\ldots,B_m\in\Sym_d(\R)$, and define
\[
 X=\nlsum_{i=1}^m g_iB_i,\qquad V_X :=\nlsum_iB_i^2,\qquad  r_X:=\dim\operatorname{span}\{B_i\},
\]
where $g_i$ are independent standard Gaussians. We call $V_X$ the (matrix) \emph{variance} and $r_X$ the (coefficient) \emph{rank} of $X$. Throughout $G$ denotes a standard scalar Gaussian. For a real symmetric $A$, the matrix $f(A)$ is defined by spectral functional calculus, so that $\det f(A)=\prod_{j=1}^d f(\lambda_j(A))$. We say that $X$ satisfies the \emph{determinant inequality at dilation $\kappa$} if
$\E\det f(X)\ge(\E f(\kappa G))^d$ for all even, log-concave $f\colon\R\to[0,\infty)$. Observe that smaller dilations mean stronger inequalities, since $f$ is maximal at $0$ and nonincreasing on $[0,\infty)$. We are now ready to state our main result.

\begin{dashedbox}
\begin{theorem}\label{thm:main}
Let $X$ be a real symmetric matrix Gaussian series of order $d$ with
$V_X\preceq I_d$ and $r_X\le d$. For every even log-concave
$f\colon\R\to[0,\infty)$, we have $\E\det f(X)\ge\bigl(\E f(\kappa G)\bigr)^d$ with $\kappa=\tfrac{13}{5}$.
\end{theorem}
\end{dashedbox}
\noindent For $f\not\equiv0$, normalize $f(0)=1$ without loss and define
$\psi(t):=-\log f(t)$ for $t\ge0$.
Thus $\psi\colon[0,\infty)\to[0,\infty]$ is convex and nondecreasing,
with $\psi(0)=0$; we call such a function a \emph{penalty}.
Applying the determinant inequality to $x\mapsto f(x/\kappa)$ gives its
equivalent \emph{penalty form}
\begin{equation}\label{eq:penalty-form}
 \mathcal Z_\psi(X;\kappa):=\E e^{-\tr\psi(|X|/\kappa)}\ge p_\psi^d,
 \qquad p_\psi:=\E e^{-\psi(|G|)}.
\end{equation}
With~\eqref{eq:penalty-form}, our proof of Theorem~\ref{thm:main} then rests on the following penalty based comparison:
\begin{dashedbox}[supporting]
\begin{theorem}[Averaged comparison]\label{thm:sharp}
If $V_X\preceq I_d$, with $r_X$ arbitrary, then
\begin{equation}\label{eq:sharp}
 \E\tr\psi(|X|) \le d\E\psi(\cstar|G|),\qquad \cstar:=\sqrt{\pi/2},
\end{equation}
for every convex nondecreasing $\psi\colon[0,\infty)\to[0,\infty]$ with $\psi(0)=0$.
The constant $\cstar$ is optimal. %
\end{theorem}
\end{dashedbox}
To understand this special value of the constant $\cstar$ consider $\psi(t)=t$, so that Theorem~\ref{thm:sharp} claims $d^{-1}\E\tr|X|\le \cstar\E|G|=1$. It can be shown that there is an
\emph{anticommuting family} (i.e., a matrix Gaussian series with symmetric
anticommuting coefficients) which fulfills Theorem~\ref{thm:sharp} in the limit
(Section~\ref{sec:sharp-proof}). The same family bounds the dilation in
Theorem~\ref{thm:main} from below, because the determinant inequality also
controls first moments. Indeed, for $f_\epsilon(x)=e^{-\epsilon|x|}$, both sides of
the determinant inequality equal $1$ at $\epsilon=0$, so comparing their
derivatives at $\epsilon=0$ gives $\kappa\ge\cstar\,d^{-1}\E\tr|X|$, which tends to
$\cstar$ along the family.
Thus, if $\kappa_{\mathrm{univ}}$ denotes the infimum of dilations
valid for every matrix series $X$ in Theorem~\ref{thm:main} and
every even log-concave function, then
\begin{equation}\label{eq:interval}
 \sqrt{\pi/2}\le\kappa_{\mathrm{univ}}\le13/5.
\end{equation}

\vskip4pt
We close the section with the consequence that motivated us: a proof of the hereditary bound needed by 
partial coloring for matrix Spencer discrepancy~\citep{akbas2026spencer}.
\begin{corr}[Hereditary small-ball bound]\label{cor:hereditary}
Let $A_1,\ldots,A_n\in\Sym_d(\R)$ be contractions, let
$\varnothing\ne S\subseteq\{1,\ldots,n\}$ have size $m$, put $D=\max\{d,m\}$, and let
$0<c\le1$. Then
\begin{equation*}
 \Pp\Bigl(\Bigl\|\nlsum_{i\in S}g_iA_i\Bigr\|
   \le\tfrac{13}{5}\sqrt{2m\log(2D/(cm))}\Bigr)\ge e^{-cm}.
\end{equation*}
\end{corr}
\begin{proof}
  Pad each $A_i$ by a zero block as needed, so that $Y=m^{-1/2}\sum_{i\in S}g_iA_i$ has order $D$, variance $V_Y \preceq I_D$ and $r_Y \le m\le D$. With $a=\sqrt{2\log(2D/(cm))}$,
  Theorem~\ref{thm:main} for $f=\ind_{[-13a/5,\,13a/5]}$ gives
\[
 \Pp\bigl(\|Y\|\le\tfrac{13}{5}a\bigr)\ge(1-u)^D,\qquad
 u=\Pp(|G|>a)\le e^{-a^2/2}=\tfrac{cm}{2D}\le\tfrac12.
\]
Since $\log(1-u)\ge-2u$ for $0\le u\le1/2$, $(1-u)^D\ge e^{-2uD}\ge e^{-cm}$; also $\|\sum_{i\in S}g_iA_i\|=\sqrt m\,\|Y\|$.
\end{proof}
For $1\le m\le d$ and fixed $c$, Corollary~\ref{cor:hereditary}
improves the dependence of the radius on $d/m$ from
$(1+\log(2d/m))^2$ to $\sqrt{\log(2d/(cm))}$, compared with
\citet[Theorem~1.3]{akbas2026spencer}, whose multiplicative constant
$C(c)$ is unspecified; the corollary also covers $m>d$.

\section{Proof of the determinant inequality}\label{sec:proofs}
The proof of Theorem~\ref{thm:main} rests on the averaged comparison,
so we prove Theorem~\ref{thm:sharp} first. The proofs use closed (lower
semicontinuous) convex penalties, which by Lemma~\ref{lem:weight-closure}
loses nothing.

\subsection{The averaged comparison}\label{sec:sharp-proof}
A convex function is an integral of hinges, so we first compare their
expectations. Moment and tail estimates give the comparison;
anticommuting coefficients then establish its optimality. Throughout,
$V_X\preceq I_d$. We use the scalar Gaussian functions
\begin{gather*}
 c_0=\sqrt{2/\pi},\qquad q(r)=\Pp(|G|\le r),\qquad T(r)=1-q(r),\\
 H(r)=\E(|G|-r)_+=c_0e^{-r^2/2}-rT(r),\qquad
 M(r)=\frac{T(r)}{c_0e^{-r^2/2}}.
\end{gather*}

\vskip4pt
\noindent\emph{\textbf{Even moments.}}
The bound $V_X\preceq I_d$ on the matrix variance controls every even moment:
\begin{equation}\label{eq:moments}
 d^{-1}\E\tr X^{2p}\le(2p-1)!!\qquad(p\ge1).
\end{equation}
For $p\ge1$, Gaussian integration by parts gives
\[
 \E\tr X^{2p}=\sum_i\sum_{k=0}^{2p-2}
 \E\tr(B_iX^kB_iX^{2p-2-k}).
\]
In a spectral basis of $X$, take absolute values of the scalar monomials
and use the weighted arithmetic--geometric mean inequality
\[
 |x|^k|y|^{2p-2-k}
 \le\frac{k}{2p-2}|x|^{2p-2}
    +\frac{2p-2-k}{2p-2}|y|^{2p-2}
\]
when $p>1$. Summing the squared matrix entries of $B_i$ and using
$V_X\preceq I_d$ bounds the term of each $k$ by $\E\tr X^{2p-2}$, so
$\E\tr X^{2p}\le(2p-1)\E\tr X^{2p-2}$. The case $p=1$ is
$\tr V_X\le d$, and induction proves \eqref{eq:moments}.

\vskip4pt
\noindent\emph{\textbf{Comparison for hinge functions.}}
Let $U$ be the absolute value of a uniformly chosen eigenvalue of $X$, so
that $\E U^{2p}=d^{-1}\E\tr X^{2p}$; then
$\E U^2\le1$, $\E U^4\le3$, and $\E U^6\le15$. The even-moment bounds \eqref{eq:moments} give, for $t>0$,
\begin{equation}\label{eq:stop}
 \E(U-t)_+\le\min\left\{
 \frac1{4t},\frac{81}{256t^3},\frac{15625}{15552t^5},
 \frac{2T(t)}{c_0}\right\}.
\end{equation}
For $0\le t\le1/2$, the stronger bound $1-t$ is available.
These bounds imply
\begin{equation}\label{eq:sharpstop}
 \E(U-t)_+\le\cstar H(t/\cstar).
\end{equation}
\begin{proof}[Proof of \eqref{eq:stop}, \eqref{eq:sharpstop}, and Theorem~\ref{thm:sharp}]
The bound $\E(U-t)_+\le1-t$ for $t\le1/2$ follows from the pointwise
inequality $(u-t)_+\le u^2/2+1/2-t$ for $u\ge0$.
For any $k>1$,
\[
 (u-t)_+\le\frac{(k-1)^{k-1}}{k^kt^{k-1}}u^k.
\]
Take $k=2,4,6$ and use \eqref{eq:moments}.
The even moments \eqref{eq:moments} also give
$\E e^{sU}\le2\E\cosh(sU)\le2e^{s^2/2}$ for $s\ge0$, and Markov's
inequality with $s=t$ gives $\Pp(U>t)\le2e^{-t^2/2}$, whose integral over
$(t,\infty)$ is the fourth term of \eqref{eq:stop}. On $0\le t\le1/2$,
$\cstar H(t/\cstar)\ge\cstar H(0)-t=1-t$.

On $[1/2,16/5]$, the interval-arithmetic computation of
Appendix~\ref{sec:arithmetic} partitions the interval into 1,350 pieces of
width $1/500$. The upper bounds in \eqref{eq:stop} decrease, so the
computation evaluates their minimum at the left endpoint of each piece and
$\cstar H(t/\cstar)$ at the right endpoint. The smallest certified gap exceeds $0.00125$.
For $t\ge16/5$, the Mills inequalities
\[
 T(t)\le c_0e^{-t^2/2}/t,
 \qquad H(y)\ge c_0e^{-y^2/2}/(y^2+3)
\]
reduce the claim to
\[
 \frac{\cstar c_0t}{2(t^2/\cstar^2+3)}
 e^{(1-\cstar^{-2})t^2/2}\ge1.
\]
This inequality holds strictly at $t=16/5$, and its logarithmic derivative
is positive thereafter: the rational factor contributes at least $-1/t$,
while $(1-\cstar^{-2})t>1/t$. For the lower bound on $H$, the rational
upper bound $M(y)\le\bar M(y):=(y^2+2)/(y^3+3y)$ follows by
differentiation. Indeed, $\bar M'-y\bar M+1=-6/(y^2(y^2+3)^2)<0$, and
integration toward infinity compares $\bar M$ with $M$, which solves
$M'=yM-1$. The identity
$H(y)=c_0e^{-y^2/2}(1-yM(y))$ finishes the argument; at $y=0$ the bound is
immediate. Hence \eqref{eq:sharpstop} holds at every threshold.

A finite $\psi$ is a mixture of hinges, $\psi(u)=\int(u-t)_+\,d\nu(t)$ with
$\nu\ge0$, and $\E(\cstar|G|-t)_+=\cstar H(t/\cstar)$. Integrating
\eqref{eq:sharpstop} against $\nu$ therefore proves
Theorem~\ref{thm:sharp}. I%
\end{proof}

\vskip4pt
\noindent\emph{\textbf{Sharpness and the universal lower bound.}}
Take real symmetric anticommuting involutions $C_1,\ldots,C_j$ and
$X=j^{-1/2}\sum_i g_iC_i$. Then
$|X|=(\chi_j/\sqrt j)I_d$ and $V_X=I_d$, where $\chi_j=|g|$ is the
Euclidean norm of $(g_1,\ldots,g_j)$. Such matrices exist for every
$j$: in dimension $d=2^j$, put
\[
 C_i=Z^{\otimes(i-1)}\otimes H_2\otimes I_2^{\otimes(j-i)},\quad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\quad
 H_2=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
The Pauli relation $ZH_2=-H_2Z$ gives $C_iC_k=-C_kC_i$ for $i\ne k$, and
$C_i^2=I_d$.
To realize $X=d^{-1/2}\sum_{i=1}^d g_iA_i$ with contractions $A_i$,
choose $j$ along powers of two and repeat each $C_i$
exactly $2^j/j$ times. Gaussian aggregation gives the same matrix series in
distribution. Since $\E\chi_j/\sqrt j\to1$, these matrices complete the
first-moment argument of Section~\ref{sec:universal} and prove the
lower bound in \eqref{eq:interval}.

\subsection{Localization and convex penalties}\label{sec:localization}
Theorem~\ref{thm:sharp} bounds an expected spectral sum, whereas
\eqref{eq:penalty-form} concerns the expectation of its exponential.
Jensen's inequality connects the two, but the resulting bound is empty
for penalties that take the value $+\infty$ and lossy otherwise.
On the norm event $\{\|X\|\le R\}$, however, only the values of $\psi$ on
a bounded interval matter, and beyond that interval $\psi$ may be
replaced by a function of linear growth. The price of restricting to the norm event is its probability, measured per dimension by
\[
 N_X(R)=-d^{-1}\log\Pp(\|X\|\le R).
\]

Fix $\kappa>0$. Let $\psi$ be finite and nonzero, and choose $r>0$
with $\psi(r)=1$; this radius sets the scale of the argument.
For $\alpha\in(0,1)$, let $\widehat\psi$ agree with $\psi$ up to
$\alpha r$ and continue along its right supporting tangent thereafter.
On the norm event $E=\{\|X\|\le\kappa\alpha r\}$ the trace penalties
$\tr\psi(|X|/\kappa)$ and $\tr\widehat\psi(|X|/\kappa)$ agree, so
$\mathcal Z_\psi(X;\kappa)\ge\E[\ind_E e^{-\tr\widehat\psi(|X|/\kappa)}]$.
The function $A\mapsto\tr\widehat\psi(|A|/\kappa)$ is convex and even,
so the superlevel sets of its negative exponential are symmetric and
convex, as is $E$. The Gaussian correlation inequality, integrated over these sets,
gives
\[
 \mathcal Z_\psi(X;\kappa)
 \ge \Pp(E)\,
 \E e^{-\tr\widehat\psi(|X|/\kappa)}.
\]
Jensen's inequality and Theorem~\ref{thm:sharp}, applied to the
convex function $\widehat\psi$ of linear growth, give
\begin{equation}\label{eq:localization-main}
 \mathcal Z_\psi(X;\kappa)^{1/d}
 \ge
 \exp\{-N_X(\kappa\alpha r)-\E\widehat\psi(b_f|G|)\},
 \qquad b_f=\cstar/\kappa.
\end{equation}

It remains to compare the right side of \eqref{eq:localization-main}
with $p_\psi$ for every convex penalty. A convex penalty is a mixture
of hinges, $\psi(t)=\int(t-h)_+\,d\nu(h)$, as in
Section~\ref{sec:sharp-proof}; its \emph{hinge measure} $\nu$ has the
initial slope as an atom at zero. A determinant inequality for each hinge
separately would not combine, because $p_\psi$ is not a product over
hinges, so we compare the two sides hinge by hinge against one measure. Since $\psi(r)=1$, the measure $d\omega(h)=(r-h)\,d\nu(h)$ on
$[0,r)$ is a probability measure. Define
\[
 \psi_{r,h}(t)=\frac{(t-h)_+}{r-h},\qquad
 p_{r,h}=\E e^{-\psi_{r,h}(|G|)},\qquad
 \psi_0=\int_{h<r}\psi_{r,h}\,d\omega(h).
\]
H\"older's inequality and $\psi_0\le\psi$ give
\begin{equation}\label{eq:holder}
 \log p_\psi\le\log p_{\psi_0}
 \le\int_{h<r}\log p_{r,h}\,d\omega(h).
\end{equation}
The expectation in \eqref{eq:localization-main} is an integral against
the same measure $\omega$, because the hinge measure of $\widehat\psi$
is $\nu$ restricted to $[0,\alpha r]$. Comparing the two integrands
reduces the determinant inequality to scalar inequalities in $r$ and
$h$, stated in Lemma~\ref{lem:hinge} below. This reduction is where
the norm event matters: its cost $N_X(\kappa\alpha r)$ is a
single term shared by all hinges, not one event per hinge.

We make the sufficient scalar inequalities explicit, in the notation
$q,T,H,M,c_0$ of Section~\ref{sec:sharp-proof}. Throughout, $V_X\preceq I_d$; this reduction needs no bound on the coefficient rank $r_X$.

With $r$ as above, a supporting tangent at $r$ shows that
$p_\psi=\E e^{-\psi(|G|)}$ satisfies
\begin{equation}\label{eq:profilemass}
 p_\psi\le q(r),\qquad 1-p_\psi\ge T(r).
\end{equation}
Indeed, $e^{-\psi}$ is at most the negative exponential of the positive part of
that tangent, a function with values in $[0,1]$ and Lebesgue integral
$r$ on $[0,\infty)$; its integral against the decreasing half-normal
density is at most $q(r)$.

For $0\le h<r$, the normalized hinge $\psi_{r,h}$ gives the closed form
\begin{equation*}
 p_{r,h}=q(h)+c_0e^{-h^2/2}M\left(h+\frac1{r-h}\right).
\end{equation*}
\begin{lemma}[Reduction to scalar hinge inequalities]\label{lem:hinge}
Let $b_f=\cstar/\kappa$, and fix $\alpha\in(0,1)$ and an upper bound
$n\ge N_X(\kappa\alpha r)$. Suppose
\begin{align}
 q(r)&\le e^{-n},\label{eq:unpriced}\\
 p_{r,h}\exp\left(\frac{b_fH(h/b_f)}{r-h}\right)&\le e^{-n}
       &&(0\le h\le\alpha r).
 \label{eq:priced}
\end{align}
Then the penalty form \eqref{eq:penalty-form} holds for every finite
closed penalty $\psi$ with $\psi(r)=1$.
\end{lemma}
\begin{proof}
The hinge representation above, with the probability measure $\omega$, gives
\[
 \E\widehat\psi(b_f|G|)
 =\int_{h\le\alpha r}\frac{b_fH(h/b_f)}{r-h}\,d\omega(h).
\]
Substituting in the localization bound~\eqref{eq:localization-main} bounds
$\mathcal Z_\psi(X;\kappa)^{1/d}$ from below.
For $h>\alpha r$, the bound $p_{r,h}\le q(r)$ and
\eqref{eq:unpriced} give $\log p_{r,h}\le-n$.
For $h\le\alpha r$, use \eqref{eq:priced} instead. Integrating
both inequalities against $\omega$ and applying the H\"older bound \eqref{eq:holder}
proves the result.
Finite measures and finite mixtures suffice by approximation; a finite
penalty has bounded slope on every compact subinterval of $(0,\infty)$.
\end{proof}

\subsection{A small-ball bound from matrix-weighted Poincar\'e inequalities}\label{sec:smallball}
The scalar inequalities depend on the matrix only through $N_X(R)$,
so what remains is a small-ball bound for the operator norm of a matrix
Gaussian series. We obtain it by tilting: multiply the Gaussian measure by
$Z^{-1}e^{-V(X/R)}$, where $V$ is nonnegative and infinite outside
the operator-norm unit ball, so that $Z\le\Pp(\|X\|\le R)$ and a lower
bound on $Z$ is an upper bound on $N_X(R)$. Scaling from zero to $X/R$ writes $-\log Z$ as an integral of expectations of
spectral quantities under the tilted measure, and matrix-weighted
Poincar\'e estimates bound those expectations. The choice of $V$ sets
the order of the bound: a determinant weight gives bounds polynomial in
$1/R$, while a logarithmic barrier that vanishes on an interior
interval gives exponential decay. Large radii require exponential decay,
since the benchmark $-\log\Pp(|G|\le r)$ itself decays like $e^{-r^2/2}$. We prove the determinant-weight bound here;
Appendix~\ref{app:engine} proves the barrier bounds.

The bounds on $N_X$ rest on one external criterion, a matrix-weighted
Poincar\'e inequality for Gaussian measures tilted by a determinant or
resolvent weight. If $p$ is a positive probability
density on an open convex domain $\Omega\subset\R^m$, $K$ is a positive
definite matrix function on $\Omega$, and $W=pK$ is smooth and
integrable, define
\[
 \Theta_{ij}(W)=(\partial_iW)W^{-1}(\partial_jW)-\partial_{ij}W.
\]
Its \emph{normalized curvature} is the block matrix
\[
 p^{-1}[K^{-1/2}\Theta_{ij}(W)K^{-1/2}]_{ij}.
\]
If $[\Theta_{ij}(W)]\succeq\gamma I_m\otimes W$ for $\gamma>0$, then
\begin{equation}\label{eq:WP}
 \E F^{\mathsf T}KF-(\E KF)^{\mathsf T}(\E K)^{-1}(\E KF)
 \le\gamma^{-1}\E\sum_i(\partial_iF)^{\mathsf T}K(\partial_iF).
\end{equation}
Expectations are under $p$, and $F$ is any $C^1$ vector field with finite
weighted square integral. The right side may be infinite. The
scalar case $K\equiv1$ is the Poincar\'e inequality for strongly
log-concave densities, a consequence of the Brascamp--Lieb variance
inequality \citep{brascamp1976extensions}; for matrix weights on $\R^m$,
the criterion follows from the Brascamp--Lieb variance inequality of
\citet[Theorem~4]{cordero2019matrix}. The convex-domain form used here
imposes no zero boundary value on $F$; \citet[Lemma~2.3]{akbas2026spencer}
prove it by Neumann estimates on compact convex subdomains and exhaustion,
following the route to Brascamp--Lieb-type inequalities through Reilly's
formula \citep{reilly1977applications,kolesnikov2017brascamp}. Approximation extends the criterion to the Lipschitz tests used
below. Appendix~\ref{sec:regularity} verifies the limiting hypotheses.

The simplest barrier is $V(Y)=-\log\det(I-Y^2)$ for $\|Y\|<1$. Its
normalizer gives
the first bound on $N_X$; Lemma~\ref{lem:small} and the verification of the scalar inequalities (Proposition~\ref{prop:closure}) both use it. Retaining the trace of the matrix variance
in the same proof gives Proposition~\ref{prop:gaussian-trace-smallball}.
Write $\ell(z)=2/(1+\sqrt{1-4z})$ for $0\le z<1/4$.
\begin{prop}\label{prop:det}
If $V_X\preceq I_d$ and $R>2$, set $\eta=R^{-2}$. Then
\begin{equation}\label{eq:detentropy}
 N_X(R)\le n_0(R):=2\log\ell(\eta)-\ell(\eta)+1.
\end{equation}
In particular,
\begin{equation*}
 N_X(R)\le2/R^2\quad(R\ge3).
\end{equation*}
\end{prop}
The proof of Proposition~\ref{prop:det} controls the determinant weight
through $\tr V_X$, which can be much smaller than $d\|V_X\|$, and keeping
that trace gives a small-ball bound with no condition on the coefficient
rank. For $R>0$ and $\beta>0$, let
\[
 W_{\beta,R}(A)=
 \begin{cases}
  \det(I-A^2/R^2)^\beta,&\|A\|<R,\\
  0,&\|A\|\ge R.
 \end{cases}
\]

\begin{prop}[Gaussian determinant small balls]\label{prop:gaussian-trace-smallball}
Let $X=\sum_i g_iB_i$ and $v=\|V_X\|$. For every $\beta>0$ and every
$R>0$ with $R\ge3\sqrt v$,
\begin{equation}\label{eq:gaussian-trace-smallball}
 \E W_{\beta,R}(X)
 \ge\exp\bigl(-2\max\{1,\beta\}\tr V_X/R^2\bigr).
\end{equation}
There is no restriction on the coefficient rank. In particular,
$\Pp(\|X\|<R)\ge\exp(-2\tr V_X/R^2)$ under the same radius condition.
\end{prop}

The proof below controls the logarithmic derivative of the
determinant expectation by $\tr V_X$, then obtains all powers $\beta$ from
the first power by Jensen's inequality and monotonicity.
Proposition~\ref{prop:gaussian-trace-smallball} is a Gaussian counterpart of the Boolean small-ball inequality of
\citet{akbas2026bsb}, which works at a
different radius scale and whose proof bounds derivatives of a
supported Gaussian density before passing to signs.
\begin{proof}[Proof of Propositions~\ref{prop:det} and
\ref{prop:gaussian-trace-smallball}]
First assume $V_X\preceq I_d$ and $R>2$. For $0\le s\le1$, put $Y_s=sX/R$
and tilt the Gaussian measure by $\det(I-Y_s^2)\ind_{\{\|Y_s\|<1\}}$; call
the normalizer $Z_s$ and the resulting probability measure $\mu_s$, with
density $p_s$.
Let $K_s=(I-Y_s)^{-1}$ and $S_s=\E_{\mu_s}K_s$.
The derivative of $\log Z_s$ is $-(2/s)\tr(S_s-I)$, as shown below,
so the task is an upper bound on the mean resolvent $S_s$, and the
weighted Poincar\'e inequality with weight $K_s$ supplies one.
With $D_i=sB_i/R$ and $E_i=K_s^{1/2}D_iK_s^{1/2}$, $W_s=p_sK_s$ has normalized
curvature
\[
 \delta_{ij}I+\Gamma^-_{ij}I+\Gamma^+_{ij}I-E_jE_i,
\]
where
$\Gamma^-_{ij}=\tr[(I-Y_s)^{-1}D_i(I-Y_s)^{-1}D_j]$ and
$\Gamma^+_{ij}=\tr[(I+Y_s)^{-1}D_i(I+Y_s)^{-1}D_j]$.
The block inequality
\begin{equation}\label{eq:block}
 [\tr(E_iE_j)I-E_jE_i]_{ij}\succeq0
\end{equation}
proves curvature at least one. For block vectors $u_i$ and
$L_b=\sum_i u_i(E_ie_b)^{\mathsf T}$, the quadratic form of the left side
of \eqref{eq:block} is
$\sum_b(\|L_b\|_F^2-\tr L_b^2)
=\tfrac12\sum_b\|L_b-L_b^{\mathsf T}\|_F^2\ge0$.
Integrability follows from the identity
$\det(I-Y_s^2)(I-Y_s)^{-1}=\det(I+Y_s)\operatorname{adj}(I-Y_s)$
on $\{\|Y_s\|<1\}$.

Test~\eqref{eq:WP} with $F=(I-Y_s)z$ for a fixed vector $z$. Evenness gives
\[
 I-S_s^{-1}\preceq\sum_iD_iS_sD_i\preceq s^2\eta\|S_s\|I.
\]
Writing $\lambda_s=\|S_s\|$, we obtain
$\lambda_s-1\le s^2\eta\lambda_s^2$.
Continuity from $\lambda_0=1$ excludes the large root, so
$S_s\preceq\ell(s^2\eta)I$. 
The numerator defining $S_s$ is bounded
by a Gaussian-integrable function, and its moving boundary has Gaussian
measure zero; these two facts justify continuity, including at $s=0$.

To retain $\tr V_X$, conjugate the inequality
$I-S_s^{-1}\preceq\sum_iD_iS_sD_i$ by $S_s^{1/2}$ and take traces:
\begin{align*}
 \tr(S_s-I)
 &\le\sum_i\tr(S_sD_iS_sD_i)\\
 &=\sum_i\|S_s^{1/2}D_iS_s^{1/2}\|_F^2
 \le\|S_s\|^2\sum_i\tr D_i^2
 \le s^2\eta\,\tr V_X\,\ell(s^2\eta)^2.
\end{align*}
Furthermore,
$S_s-I=\E_{\mu_s}[Y_s^2(I-Y_s^2)^{-1}]$ and
\[
 -\frac{d}{ds}\log Z_s
 =\frac2s\tr(S_s-I)\le2s\eta\,\tr V_X\,\ell(s^2\eta)^2.
\]
The determinant vanishes on the boundary, so differentiation creates
no boundary term. All integrals may be taken on the coefficient support:
removing a kernel preserves $V_X$, and for $s>0$ the boundary lies in
the zero set of the nonzero polynomial $\det(I-Y_s^2)$.
Since $\ell$ satisfies $(\ell(u)-1)/u=\ell(u)^2$, substituting
$u=s^2\eta$ and then $u=(\ell-1)/\ell^2$ gives
\begin{equation}\label{eq:trace-det-integral}
 -\log Z_1\le\tr V_X\int_0^\eta\ell(u)^2\,du
 =\tr V_X\,n_0(R).
\end{equation}
Since $\tr V_X\le d$ and $Z_1\le\Pp(\|X\|\le R)$, \eqref{eq:detentropy}
follows. For $u\le1/9$, $\ell(u)\le4/3$, so $n_0(R)<2\eta=2/R^2$ when
$R\ge3$.

For general $v=\|V_X\|>0$, apply \eqref{eq:trace-det-integral} to
$X/\sqrt v$ at radius $R/\sqrt v$. This rescaling yields
\[
 \E W_{1,R}(X)\ge\exp\Bigl(-\frac{\tr V_X}{v}\,n_0(R/\sqrt v)\Bigr)
 \qquad(R>2\sqrt v).
\]
The determinant weight $W_{1,R}$ takes values in $[0,1]$. For $\beta\ge1$,
Jensen gives $\E W_{1,R}^{\beta}\ge(\E W_{1,R})^\beta$;
for $0<\beta\le1$, one has $W_{1,R}^\beta\ge W_{1,R}$.
The bound $n_0(R/\sqrt v)\le2v/R^2$ for $R\ge3\sqrt v$ proves
\eqref{eq:gaussian-trace-smallball}. The probability bound uses
$W_{1,R}\le\ind_{\{\|X\|<R\}}$.
If $v=0$, all $B_i$ vanish and both conclusions hold with equality.
\end{proof}

Removing the quadratic term from the barrier improves
\eqref{eq:detentropy} to order $R^{-3}$ (Theorem~\ref{thm:cubic}), higher
moments improve its leading coefficient
(Proposition~\ref{prop:completion}), and a logarithmic barrier that
vanishes on an interior interval gives the exponential bound
\eqref{eq:flatnew} (Proposition~\ref{prop:flat});
Appendix~\ref{app:engine} proves all three. Let $n(R)$ be the minimum of
\eqref{eq:detentropy}, \eqref{eq:cubic}, \eqref{eq:momententropy} for
$3\le P\le8$, and \eqref{eq:flatnew} with $a=77/100$, $b=7/10$, omitting
a formula whenever its stated domain or positivity condition fails.
Thus $N_X(R)\le n(R)$ wherever $R>2$.

\subsection{Small radii}\label{sec:small}
At small $r$ the norm event $\{\|X\|\le\kappa\alpha r\}$ is itself a
small ball, and the tilt estimates, which need $R>2$, no longer apply.
The proof instead rescales the coefficient vector by $g\mapsto sg$,
with $s\le1$, and retains the Gaussian density ratio. The Jacobian
contributes $s^{r_X}\ge s^d$, which is where the hypothesis $r_X\le d$ on the coefficient rank enters. Lemma~\ref{lem:small} gives the resulting
determinant bound.

Let $R\ge11/4$ and set
\[
 \lambda=\ell(R^{-2}),\qquad v_R=(R^2+2)^{-1},\qquad s=\kappa r/R\le1.
\]
Here $n_0(R)=2\log\lambda-\lambda+1$ is the bound \eqref{eq:detentropy}.
\begin{lemma}[Localization by Gaussian rescaling]\label{lem:small}
If $V_X\preceq I_d$ and $r_X\le d$, then every finite closed penalty $\psi$
with $\psi(r)=1$ satisfies
\begin{equation}\label{eq:low}
 \mathcal Z_\psi(X;\kappa)^{1/d}\ge
 s\exp\{(1-s^2)(3/2-\lambda)-n_0(R)-\sqrt{v_R}-\log(1-v_R)\}.
\end{equation}
\end{lemma}
The positive term $(1-s^2)(3/2-\lambda)$ comes from the
Radon--Nikodym factor of the rescaling.

\begin{proof}[Proof of Lemma~\ref{lem:small}]
Remove the kernel of the coefficient map, so $m=r_X\le d$.
Let $Y=X/R$ and
\[
 d\mu=Z_R^{-1}\det(I-Y^2)\ind_{\{\|Y\|<1\}}d\gamma_m,
 \qquad V=-\log\det(I-Y^2).
\]
Proposition~\ref{prop:det} and its proof give $Z_R\ge e^{-dn_0(R)}$ and
\[
 A:=\E_\mu\tr[Y^2(I-Y^2)^{-1}]\le d(\lambda-1).
\]
Scalar Gaussian integration by parts gives the exact identity
\begin{equation}\label{eq:coefficientenergy}
 \E_\mu|g|^2=m-2A.
\end{equation}
If $Q=[\tr B_iB_j]$, the total potential of $\mu$ has Hessian at least
$I_m+2Q/R^2$. The Brascamp--Lieb variance inequality
\citep{brascamp1976extensions}, applied to linear functions, yields
\[
 \Cov_\mu(g)\preceq(I_m+2Q/R^2)^{-1},
\]
and evenness makes the mean zero. The eigenvalues of $Q$ sum to at most $d$ and
there are at most $d$ of them. Concavity of $u/(1+2u/R^2)$ gives
\[
 v:=d^{-1}\E_\mu\tr Y^2
 \le\frac1{R^2+2}=v_R.
\]
Spectral Jensen and Cauchy--Schwarz also give
\[
 d^{-1}\E_\mu V\ge-\log(1-v),\qquad
 d^{-1}\E_\mu\tr|Y|\le\sqrt v.
\]

With $s=\kappa r/R$, the change of variables $g\mapsto sg$ gives exactly
\[
 \mathcal Z_\psi(X;\kappa)
 =s^m\E_\gamma\exp\{(1-s^2)|g|^2/2-\tr\psi(s|X|/\kappa)\}.
\]
Restricting this integral to the support of $\mu$, replacing $d\gamma$
by $Z_Re^V\,d\mu$, and applying Jensen's inequality bound it from below.
Because $\psi(r)=1$ and $\psi(0)=0$, convexity gives $\psi(rt)\le t$ for
$0\le t\le1$, so $\tr\psi(s|X|/\kappa)=\tr\psi(r|Y|)\le\tr|Y|$ on this
support.
Combining these facts with \eqref{eq:coefficientenergy} gives
\begin{align*}
 d^{-1}\log\mathcal Z_\psi
 &\ge\frac md\left(\log s+\frac{1-s^2}{2}\right)-n_0(R)
       -(1-s^2)(\lambda-1)-\log(1-v)-\sqrt v\\
 &\ge\log s+(1-s^2)(3/2-\lambda)-n_0(R)
       -\log(1-v_R)-\sqrt{v_R}.
\end{align*}
For the second line, $\log s+(1-s^2)/2\le0$ and $m/d\le1$.
Moreover, $\sqrt v+\log(1-v)$ increases for
$0\le v\le(\sqrt2-1)^2$, and $v_R$ is in this range for $R\ge11/4$.
Lemma~\ref{lem:small} follows. Its right side increases as a function
of $r$ when $s\le1$: its logarithmic derivative is
$r^{-1}[1-2(3/2-\lambda)s^2]>0$. This monotonicity validates the
interval comparisons in the proof of Proposition~\ref{prop:closure}.
\end{proof}

\subsection{Completion of the proof}\label{sec:completion}
Together these estimates cover all $r>0$: Lemma~\ref{lem:small} handles
small radii, Lemma~\ref{lem:hinge} handles a compact interval, and an
analytic tail estimate handles large radii. Proposition~\ref{prop:closure}
verifies the scalar inequalities by exact interval arithmetic on the
compact interval and by monotonicity at both ends;
Appendix~\ref{app:completion} proves it, together with the large-radius
tangent bound \eqref{eq:tailfunctional}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $\kappa=13/5$. The zero function is immediate. Otherwise normalize
$f(0)=1$; by Lemma~\ref{lem:weight-closure} its penalty $\psi$ may be
taken closed, and it suffices to prove the penalty form
\eqref{eq:penalty-form}. The zero penalty gives equality.

Let $\psi$ be finite and nonzero. Lemmas~\ref{lem:hinge}
and~\ref{lem:small} are stated at the radius where the penalty reaches
one, so choose $r>0$ with $\psi(r)=1$; by \eqref{eq:profilemass},
$p_\psi\le q(r)$ and $T(r)\le1-p_\psi$. For $r\le24/25$,
Lemma~\ref{lem:small} and part~(1) of Proposition~\ref{prop:closure}
give $\mathcal Z_\psi(X;\kappa)^{1/d}\ge q(r)\ge p_\psi$. For
$24/25\le r\le16/5$, part~(2), with $n=n(\kappa\alpha r)\ge
N_X(\kappa\alpha r)$, supplies the hypotheses of
Lemma~\ref{lem:hinge}, which gives \eqref{eq:penalty-form}. For
$r\ge16/5$, the tangent bound \eqref{eq:tailfunctional} and part~(3)
give $-d^{-1}\log\mathcal Z_\psi(X;\kappa)\le(9/50+77/100)(1-p_\psi)
<1-p_\psi\le-\log p_\psi$.

An extended-valued closed penalty is the increasing limit of the finite
penalties $\psi_k(t)=\inf_{0\le u\le t}\{\psi(u)+k(t-u)\}$, and bounded
convergence on both sides of \eqref{eq:penalty-form} completes the proof.
\end{proof}

\section{The determinant inequality at the conjectured dilation}\label{sec:endpoint}
Theorem~\ref{thm:main} leaves the gap \eqref{eq:interval} between the
dilation $13/5$ and the lower bound $\cstar$ forced by the anticommuting
family. The localization proof of Theorem~\ref{thm:main} cannot close this
gap: its small-ball estimate decays too slowly to reach any dilation at
most $\sqrt2$. The lower bound $\cstar$ suggests the following universal statement; we call
$\cstar$ the \emph{conjectured dilation}.

\begin{dashedbox}
\begin{conj}\label{conj:optimal-gsd}
For every integer $d\ge1$, let
$X=\sum_{i=1}^m g_iB_i\in\Sym_d(\R)$, where the $g_i$ are independent
standard Gaussians and the $B_i$ are real symmetric matrices satisfying
$\sum_iB_i^2\preceq I_d$ and $\dim\operatorname{span}\{B_1,\ldots,B_m\}\le d$.
Then, for every even log-concave $f\colon\R\to[0,\infty)$,
\begin{equation*}
 \E\det f(X)\ge\bigl(\E f(\cstar G)\bigr)^d,
 \qquad \cstar=\sqrt{\pi/2}.
\end{equation*}
\end{conj}
\end{dashedbox}

\subsection{An entropy route to the conjectured dilation}\label{sec:entropy-route}
The averaged comparison alone does not control a determinant.
An exact characterization becomes possible when we allow a change
of the coefficient law and bound its relative entropy.
To state it, regard $X$ as a function of its coefficients,
$X(x)=\sum_ix_iB_i$ for $x\in\R^m$, so that $X=X(g)$ with $g\sim\gamma_m$ standard Gaussian on $\R^m$,
and let $\gamma_+$ be the law of $|G|$. For probability measures $\nu,\mu$, write
$D(\nu\Vert\mu)=\int\log(d\nu/d\mu)\,d\nu$ when $\nu\ll\mu$,
and $D(\nu\Vert\mu)=+\infty$ otherwise.
For a coefficient law $\nu$ on $\R^m$, define its average absolute
spectral law by
\[
 \int h\,d\sigma_{\nu,\kappa}
 =\frac1d\int\tr h(|X(x)|/\kappa)\,d\nu(x).
\]
For laws on $[0,\infty)$ with finite first moments, write
$\sigma\preceq_{\mathrm{icx}}\eta$ for \emph{increasing convex order}:
$\int h\,d\sigma\le\int h\,d\eta$ for every finite convex
nondecreasing $h$, allowing infinite integrals.

To enforce this order, minimize the relative entropy of the
coefficient law:
\begin{equation}\label{eq:entropy-cost}
 \mathcal I_{X,\kappa}(\eta)
 :=\inf_{\nu:\,\sigma_{\nu,\kappa}\preceq_{\mathrm{icx}}\eta}
               D(\nu\Vert\gamma_m).
\end{equation}

\begin{dashedbox}[supporting]
\begin{theorem}[Entropy characterization of the determinant inequality]\label{prop:entropy-gsd}
Let $\kappa>0$. A matrix Gaussian series $X$ satisfies the determinant inequality at dilation $\kappa$ if and only if
\begin{equation}\label{eq:entropy-gsd}
 \mathcal I_{X,\kappa}(\eta)\le dD(\eta\Vert\gamma_+)
 \qquad\text{whenever }D(\eta\Vert\gamma_+)<\infty.
\end{equation}
For such $\eta$, the infimum in \eqref{eq:entropy-cost} is finite
and attained. In particular, \eqref{eq:entropy-gsd} holds at $\kappa=13/5$
under the hypotheses of Theorem~\ref{thm:main}.
\end{theorem}
\end{dashedbox}
\begin{proof}[Proof that \eqref{eq:entropy-gsd} implies the determinant inequality]
The Gibbs variational identity connects entropy with the determinant:
\begin{equation}\label{eq:gibbs-connections}
 -\log\int e^{-W}\,d\mu
 =\inf_\xi\Bigl\{D(\xi\Vert\mu)+\int W\,d\xi\Bigr\}
 \qquad(W\ge0).
\end{equation}
Fix a finite closed convex penalty $\psi$ and tilt the scalar law to
$d\eta=p_\psi^{-1}e^{-\psi}\,d\gamma_+$. This law has finite entropy.
By \eqref{eq:entropy-gsd} and attainment, choose a coefficient law
$\nu$ with $D(\nu\Vert\gamma_m)\le dD(\eta\Vert\gamma_+)$ and
$\sigma_{\nu,\kappa}\preceq_{\mathrm{icx}}\eta$. Then
\[
 \begin{aligned}
 -\log\mathcal Z_\psi(X;\kappa)
 &\le D(\nu\Vert\gamma_m)+d\int\psi\,d\sigma_{\nu,\kappa}\ \le\  d\Bigl(D(\eta\Vert\gamma_+)+\int\psi\,d\eta\Bigr)
 =-d\log p_\psi.
 \end{aligned}
\]
Increasing finite convex approximations and
Lemma~\ref{lem:weight-closure} give all functions.
Appendix~\ref{app:connections} proves attainment and the converse:
convex separation enforces finite collections of hinge constraints,
and entropy compactness passes to all hinges.
\end{proof}

At $\eta=\gamma_+$, the entropy bound \eqref{eq:entropy-gsd} forces $\nu=\gamma_m$ and reduces to
the averaged comparison
$\sigma_{\gamma_m,\kappa}\preceq_{\mathrm{icx}}\gamma_+$.
Theorem~\ref{thm:sharp} establishes this case at $\kappa=\cstar$; the
determinant inequality requires the entropy bound for every scalar law
$\eta$. Conjecture~\ref{conj:optimal-gsd} is therefore equivalent to
\eqref{eq:entropy-gsd} at $\kappa=\cstar$ for every matrix Gaussian
series it covers.

\subsection{Two special cases}
The localization proof uses Jensen's inequality in
\eqref{eq:localization-main}. At $\kappa=\cstar$, even a linear penalty
$\psi(t)=at$ leaves the strict gap $e^{-a\E|G|}<\E e^{-a|G|}$ for $a>0$,
so \eqref{eq:localization-main} cannot reach $\cstar$ for this penalty,
even if the norm event has probability one. The entropy route of
Section~\ref{sec:entropy-route}, with a Gaussian trial law for the
coefficients, avoids this loss for linear--quadratic penalties and
reaches $\cstar$. The result depends on the ratio $r_X/d$ of coefficient
rank to order, through $\theta_*:=1/(\pi-2)=0.875969\ldots$.
\begin{theorem}[Linear--quadratic penalties at the conjectured dilation]
\label{thm:endpoint}
Suppose the matrix variance and coefficient rank satisfy $\tr V_X\le d$ and $r_X\le\theta_*d$; since $\theta_*>7/8$,
the condition $r_X\le7d/8$ suffices. For every $a,b\ge0$,
the function $f(x)=e^{-a|x|-bx^2}$ satisfies
\begin{equation}\label{eq:endpoint}
 \E e^{-a\tr|X|/\cstar-b\tr X^2/\cstar^2}
 \ge\bigl(\E e^{-a|G|-bG^2}\bigr)^d.
\end{equation}
The constant $\cstar$ cannot be decreased uniformly over this class, even
when $b=0$.
\end{theorem}
With the trial law $N(0,s^2I)$ in \eqref{eq:gibbs-connections}, the
penalty term is proportional to $d$ and the entropy to $r_X$.
Optimizing over $s$ reduces the proof to a scalar comparison with
$-\log\E e^{-a|G|}$; Appendix~\ref{app:endpoint-calculus} proves it and
identifies $\theta_*$ as the largest value of $r_X/d$ allowed by this
estimate.

To treat every even log-concave function, we compare the trace penalty
with a sum of scalar penalties of $d$ Gaussian projections of the
coefficients. This comparison keeps the product inside the expectation,
where the Gaussian correlation inequality applies. An ellipsoidal bound
$\|X(x)\|\le\sqrt{x^{\mathsf T}Qx}$ with $\tr Q\le1$ on the operator norm
makes it possible even when the absolute eigenvalues differ, and gives
the determinant inequality at $\cstar$ once $d$ exceeds a threshold
depending on $Q$ (Theorem~\ref{thm:ellipsoid-endpoint}). The isotropic
case $Q=I_r/r$ covers all sufficiently large members of the
anticommuting family that forces $\cstar$
(Proposition~\ref{prop:radial-endpoint}). Orthogonal sums and averages
of orthogonal conjugates extend the determinant inequality to further
matrix Gaussian series (Appendix~\ref{sec:orthogonal-sums}).

\begin{aiusage}  %
The results in this paper were developed through extensive use of AI
assistants: OpenAI's GPT~Pro for the main line of argument, including
Theorem~\ref{thm:main}, the verification of its scalar inequalities, and
Theorem~\ref{thm:endpoint}; and Anthropic's Claude for the results under
an ellipsoidal norm bound in Appendix~\ref{sec:ellipsoid-endpoint}, Proposition~\ref{prop:gaussian-trace-smallball}, Appendix~\ref{app:connections}, and the
writing, positioning, and literature search. None of the claims were
obtained zero-shot: they emerged through sustained back-and-forth
discussion, including failed attempts, counterexamples, audits, and
repairs.
\end{aiusage}

\aiacknowledgements

\appendix
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\begingroup
\renewcommand{\contentsname}{Appendix contents}
\tableofcontents
\endgroup
\section{Coefficient rank and support endpoints}\label{app:prelim}
This appendix proves two facts about the hypotheses of
Theorem~\ref{thm:main}: the hypothesis $r_X\le d$ on the coefficient rank is necessary, and the support endpoints of a
function can be closed without changing either side of the determinant
inequality.
\subsection{Coefficient rank and small-ball probabilities}\label{app:rank}
This necessity follows from small-ball probabilities. Remove the kernel of the
coefficient map $x\mapsto X(x)$, so that it is injective on $\R^r$ and
$r=r_X$.
\begin{prop}[Small balls on the coefficient support]\label{prop:rank-smallball}
Suppose $x\mapsto X(x)$ is injective on $\R^r$ and $r\ge1$.
Define
\[
 K=\{x:\|X(x)\|\le1\},\qquad
 v_K=(2\pi)^{-r/2}\operatorname{vol}_r(K),\qquad
 R_K=\max_{x\in K}|x|.
\]
For every $t>0$,
\begin{equation}\label{eq:rank-smallball}
 v_K t^r e^{-R_K^2t^2/2}
 \le\Pp(\|X\|\le t)\le v_K t^r.
\end{equation}
Consequently $\Pp(\|X\|\le t)\sim v_K t^r$ as $t\downarrow0$.
If $X$ satisfies the determinant inequality at a finite dilation $\kappa$, then $r\le d$;
when $r=d$, necessarily
$v_K\kappa^d\ge(2/\pi)^{d/2}$.
\end{prop}
\begin{proof}
Injectivity makes $\|X(\cdot)\|$ a norm, so $K$ is a compact convex
body with positive volume. Changing variables $x=ty$ gives
\[
 \Pp(\|X\|\le t)
 =(2\pi)^{-r/2}t^r\int_{K}e^{-t^2|y|^2/2}\,dy.
\]
Bounding the integrand proves \eqref{eq:rank-smallball} and its
asymptotic. The interval-indicator instance of the determinant inequality gives
$\Pp(\|X\|\le\kappa t)\ge\Pp(|G|\le t)^d$.
Since $\Pp(|G|\le t)\sim\sqrt{2/\pi}\,t$, comparison of powers and then
coefficients proves the final assertions.
\end{proof}

\subsection{Support endpoints of log-concave functions}\label{app:closure}
The proofs use closed penalties (Section~\ref{sec:proofs}); the
following lemma justifies that convention.
\begin{lemma}[Support-endpoint closure]\label{lem:weight-closure}
Let $f$ be a normalized even log-concave function. There is an
upper-semicontinuous normalized even log-concave function $\bar f$
that agrees with $f$ except possibly at the two endpoints of a bounded
positive support. For every real symmetric matrix Gaussian series $X$ and every $\kappa>0$, the scalar and determinant expectations agree: 
\[
 \E f(G)=\E\bar f(G),\qquad
 \E\det f(X/\kappa)=\E\det\bar f(X/\kappa).
\]
\end{lemma}
\begin{proof}
The positive support of $f$ is a symmetric interval containing zero.
If it is $\{0\}$, then $f$ is already upper semicontinuous.
Otherwise $\log f$ is finite and concave in the interior of its support,
and hence continuous there. If the support has finite radius $a>0$,
extend $f$ at $\pm a$ by its interior one-sided limit and keep it zero
outside. The endpoint value of $f$ is at most this limit, by log-concavity
along the segment from zero. Extending $\log f$ by its one-sided limits
preserves concavity, so the resulting $\bar f$ is even, log-concave,
and upper semicontinuous. An unbounded symmetric support is all of $\R$,
where no extension is needed.

The scalar Gaussian assigns zero mass to $\pm a$. For the matrix
expectation, write $X$ on its Gaussian coefficient support.
Each polynomial $\det(X\mp\kappa aI_d)$ is nonzero at the zero
coefficient vector and therefore vanishes on a Lebesgue-null set.
Consequently $X/\kappa$ almost surely has no eigenvalue equal to
$\pm a$. The products defining the determinants then agree almost
surely, proving both identities.
\end{proof}

\section{Matrix-weighted Poincar\'e estimates for small-ball probabilities}\label{app:engine}
This appendix proves the sharper bounds on the negative log probability
$N_X(R)$ stated in Section~\ref{sec:smallball}. Throughout,
$V_X\preceq I_d$, the coefficient rank $r_X$ is arbitrary, and $\ell$ is
the function of Section~\ref{sec:smallball}.
\subsection{Convex tilts}
The tilts used below are all even and log-concave, so the following
comparison applies to them.
\begin{lemma}[Even convex observables under an even convex tilt]
\label{lem:tilt-domination}
Let $d\mu=Z^{-1}e^{-V}d\gamma_m$, where $V\colon\R^m\to(-\infty,\infty]$
is even and convex, and $0<Z<\infty$. If $F\ge0$ is an even convex
function, then
\[
 \E_\mu F\le\E_{\gamma_m}F.
\]
\end{lemma}
\begin{proof}
For each real $u$, the set $C_u=\{F\le u\}$ is symmetric and convex.
Integrating the Gaussian correlation inequality between $C_u$ and the symmetric convex
superlevel sets of $e^{-V}$ gives
$\E_\gamma[\mathbf1_{C_u}e^{-V}]\ge\gamma(C_u)Z$.
Thus $\mu(F>u)\le\gamma(F>u)$, and integration of the tails proves the
claim. Truncation handles an infinite expectation. Adding a constant
to $V$ does not affect the argument.
\end{proof}

For $Y=\sum_i g_iD_i$ with $\sum_iD_i^2\preceq\xi I$, change the
Gaussian density by a factor proportional to $e^{-V}$, where $V$ is
even and convex. Under the resulting measure $\mu$,
Lemma~\ref{lem:tilt-domination}, applied to $\tr Y^{2p}$, gives
\begin{equation}\label{eq:tiltmoments}
 \E_\mu\tr Y^{2p}\le d(2p-1)!!\xi^p.
\end{equation}
The barrier argument of Section~\ref{app:flat} uses the following
tail bound:
\begin{equation}\label{eq:momenttail}
 \E_\mu\tr\ind_{\{|Y|>u\}}
 \le\frac32d\exp\left(-\frac{u^2}{2\xi}\right)
 \quad\text{if }u/\sqrt\xi\ge4.
\end{equation}
Its proof uses the factorial estimate
$(2p-1)!!\le\sqrt2(2p/e)^p$: if
$a_p=(2p-1)!!/(2p/e)^p$ and $t=(2p+1)^{-1}$, then
\[
 \log(a_{p+1}/a_p)
 =1-\frac{\operatorname{arctanh}t}{t}-\frac12\log(1-t^2)
 =\nlsum_{k\ge1}\left(\frac1{2k}-\frac1{2k+1}\right)t^{2k}>0.
\]
Stirling's formula gives $a_p\to\sqrt2$, establishing the bound.
For $x=u/\sqrt\xi\ge4$, put $A=x^2/2\ge8$ and take the integer $p$
nearest to $A$. Taylor's theorem for $v\log(v/A)-v+A$ gives
\[
 p\log(p/A)-p+A\le\frac1{8(A-1/2)}\le\frac1{60}.
\]
Markov's inequality and \eqref{eq:tiltmoments} now yield
$\sqrt2e^{1/60}de^{-x^2/2}<\frac32de^{-x^2/2}$.
Indeed, $e^{1/60}\le60/59$ and $2(60/59)^2<9/4$.

\subsection{Block Gram identities}\label{sec:block}
Besides the block inequality \eqref{eq:block}, the curvature computations
below use two further block inequalities for symmetric matrices $D_i$
and $E_i$. The calculation behind \eqref{eq:block}, followed by
Frobenius Cauchy--Schwarz, gives
\begin{equation}\label{eq:mixed}
 [D_jE_i+E_jD_i]_{ij}
 \preceq b[\tr(D_iD_j)]_{ij}\otimes I
       +b^{-1}[\tr(E_iE_j)]_{ij}\otimes I\quad(b>0).
\end{equation}
Also, if $\sum_iD_i^2\preceq tI$, then
$[D_jD_i]_{ij}\preceq tI$: use
$\sum_{ij}\langle D_ju_i,D_iu_j\rangle
\le\sum_{ij}\|D_ju_i\|^2$.

\subsection{Removing the quadratic term from the barrier}\label{sec:cubic}
The bound of Proposition~\ref{prop:det} is of order $R^{-2}$, the order
of the quadratic part of $-\log\det(I-Y^2)$. Removing that part from
the barrier, and bounding $\tr Y^2$ by the convex-tilt domination of
Lemma~\ref{lem:tilt-domination} instead, improves the order to
$R^{-3}$.
\begin{theorem}\label{thm:cubic}
For $\sum_iB_i^2\preceq I_d$, $R>\sqrt5$, define
\[
 \eta=R^{-2},\quad \lambda=\frac2{1+\sqrt{1-4\eta/(1-\eta)}},\quad
 D=\frac{\lambda^2(\lambda+4)}{(1-\eta)^2}.
\]
Then
\begin{equation}\label{eq:cubic}
 N_X(R)\le n_1(R):=\frac{\sqrt D}{R^3}+\frac{D}{2R^4}.
\end{equation}
The leading coefficient in~\eqref{eq:cubic} is $\sqrt5$ as $R\to\infty$.
\end{theorem}
\begin{proof}
Let $s(x)=-\log(1-x^2)-x^2$ for $|x|<1$.
For $b>0$, put $\alpha=1+b^{-1}$ and use the tilt
\[
 V(Y)=\frac b2\tr Y^2+\alpha\tr s(Y),\qquad
 d\mu_t=Z_t^{-1}e^{-V(Y_t)}\mathbf1_{\{\|Y_t\|<1\}}d\gamma_m,
 \quad Y_t=tX/R.
\]
The scalar function $s$ is convex and nonnegative, so $\mu_t$ is an even
log-concave tilt of Gaussian measure. Lemma~\ref{lem:tilt-domination},
applied to the even convex function $\tr Y_t^2$, gives
\begin{equation}\label{eq:secondmoment}
 \E_{\mu_t}\tr Y_t^2\le d\eta t^2.
\end{equation}

We next verify curvature for the resolvent weight $K=(I-Y_t)^{-1}$.
Write $D_i=tB_i/R$, $E_i=K^{1/2}D_iK^{1/2}=D_i+\Delta_i$, and
$\Gamma_D=[\tr D_iD_j]$, $\Gamma_\Delta=[\tr\Delta_i\Delta_j]$.
If $\mathcal H$ is the coefficient Hessian of $\tr s(Y_t)$, then
\begin{equation}\label{eq:tailcurvature}
 \Gamma_\Delta\preceq\mathcal H.
\end{equation}
To check \eqref{eq:tailcurvature}, diagonalize $Y_t$ and set
$r_a=(1-x_a)^{-1}$, $p_a=(1+x_a)^{-1}$.
The respective coefficients in these Gram forms are
$(\sqrt{r_ar_b}-1)^2$ and $r_ar_b+p_ap_b-2$.
The second dominates the first because
$p_ap_b+2\sqrt{r_ar_b}\ge3$, by AM--GM and
$p_ap_br_ar_b\ge1$.

By~\eqref{eq:block} and~\eqref{eq:mixed},
\[
 [E_jE_i]\preceq\eta t^2I+b\Gamma_D\otimes I+
                       (1+b^{-1})\mathcal H\otimes I.
\]
The last two terms are exactly the Hessian of $V$.
Thus $p_tK$ has curvature at least $c_t=1-\eta t^2$.
All matrix weights are integrable: $\alpha>1$ and the remaining
factor $e^{(\alpha-b/2)\tr Y_t^2}$ is bounded on the spectral domain.

The inverse-weight test and continuation argument from
Proposition~\ref{prop:det} give
\[
 \|S_t\|\le\lambda_t:=\frac2{1+\sqrt{1-4\zeta_t}},\qquad
 S_t=\E_{\mu_t}K,\qquad
 \zeta_t=\frac{\eta t^2}{1-\eta t^2}<\frac14.
\]
Let $M_t=\tr(S_t-I)$ and
$Q_t=(I-Y_t^2)^{-1}$. We claim
\begin{equation}\label{eq:fourth}
 \E_{\mu_t}\tr[Y_t^4Q_t]
 \le\zeta_t(\lambda_t+4)M_t
 \le dD\eta^2t^4.
\end{equation}
Apply~\eqref{eq:WP} to the columns of $F=Y_t^2$ and sum.
The weighted-mean term is
$\tr[(S_t-I)S_t^{-1}(S_t-I)]
\le(\lambda_t-1)M_t/\lambda_t$.
For the derivative term, evenness permits replacing $K$ by $Q_t$.
In an eigenbasis of $Y_t$, write $q_a=(1-x_a^2)^{-1}$.
The elementary inequality
\[
 (x_a+x_b)^2(q_a+q_b)
 \le4(x_a^2q_a+x_b^2q_b)
\]
follows from $(x_a+x_b)^2\le2(x_a^2+x_b^2)$ and
$(x_a^2-x_b^2)(q_a-q_b)\ge0$.
Symmetrizing the derivative energy over $a,b$ therefore gives
\[
 \E_{\mu_t}\nlsum_i\tr[(D_iY_t+Y_tD_i)Q_t(D_iY_t+Y_tD_i)]
 \le4\eta t^2M_t.
\]
Since $(\lambda_t-1)/\lambda_t=\zeta_t\lambda_t$,
$M_t\le d\zeta_t\lambda_t^2$, and $\lambda_t\le\lambda$, the claim follows.

Finally, differentiating the partition function yields
\[
 -\frac d{dt}\log Z_t
 =\frac1t\E_{\mu_t}\{b\tr Y_t^2+2\alpha\tr[Y_t^4Q_t]\}.
\]
Integrating~\eqref{eq:secondmoment} and~\eqref{eq:fourth} gives
\[
 -d^{-1}\log Z_1\le \frac{b\eta}{2}
       +\frac{(1+b^{-1})D\eta^2}{2}.
\]
Choose $b=\sqrt{D\eta}$ and use $Z_1\le\Pp(\|X\|\le R)$.
Hence \eqref{eq:cubic} holds.
\end{proof}

\subsection{Bounds from higher moments}\label{app:moment}
Keeping more moments of the logarithmic barrier improves the leading
coefficient in \eqref{eq:cubic}. For fixed $P\ge4$, the resulting leading
coefficient is $\sqrt3$.
\begin{prop}[Higher-moment bound]\label{prop:completion}
For $R>\sqrt5$, set $\eta=R^{-2}$, $z=\eta/(1-\eta)$, and $\delta=\ell(z)-1$.
For an integer $P\ge3$
with $d_P=1-\delta-P^2z>0$, define
\begin{equation*}
 B_P(R)=\nlsum_{j=2}^{P-2}\frac{(2j-1)!!}{j}\eta^j
       +\frac{(2P-3)!!}{(P-1)d_P}\eta^{P-1}.
\end{equation*}
The sum is empty for $P=3$. Then
\begin{equation}\label{eq:momententropy}
 N_X(R)\le n_P(R):=\sqrt{2\eta B_P(R)}+B_P(R).
\end{equation}
\end{prop}
The verification of the scalar inequalities (Proposition~\ref{prop:closure}) uses the best of
\eqref{eq:detentropy}, \eqref{eq:cubic}, and \eqref{eq:momententropy} with
$3\le P\le8$.

\begin{proof}
Fix $\beta>0$ and use the tilt of Theorem~\ref{thm:cubic} with $b=\beta$,
$Y_t=tX/R$, variance $\xi_t=t^2/R^2$, curvature $1-\xi_t$, and
$z_t=\xi_t/(1-\xi_t)$. Put
\[
 K=(I-Y_t)^{-1},\quad Q=(I-Y_t^2)^{-1},\quad S=\E_\mu K=\E_\mu Q,
 \quad\delta_t=\ell(z_t)-1,
\]
and $J_p=\E_\mu\tr Y_t^{2p}Q$. Apply the weighted Poincar\'e inequality
to the columns of $F=Y_t^p$.

Its mean term is at most $\|\E K Y_t^p\|_F^2$ because $S\succeq I$.
If $p$ is even, $\E KY_t^p=\E QY_t^p$. Factoring the integrand as
$(Y_tQ^{1/2})(Y_t^{p-1}Q^{1/2})^T$ and using
$\E Y_t^2Q=S-I\preceq\delta_t I$ bounds the squared Frobenius norm
by $\delta_t J_{p-1}$. If $p$ is odd, evenness gives
$\E KY_t^p=\E QY_t^{p+1}$; use the factors $Y_t^2Q^{1/2}$ and
$Y_t^{p-1}Q^{1/2}$ instead. The operator bound
$\E Y_t^4Q\preceq S-I$ gives the same conclusion. These operator bounds
are weighted Cauchy--Schwarz inequalities; no independence is used.

For the derivative term, put
$D_p(x,y)=\sum_{k=0}^{p-1}x^ky^{p-1-k}$ and $q_x=(1-x^2)^{-1}$.
The integral formula for the divided difference, followed by convexity
of $|\cdot|^{2p-2}$, gives
\[
 |D_p(x,y)|^2\le\frac{p^2}{2}(|x|^{2p-2}+|y|^{2p-2}).
\]
Monotonicity of $q_x$ as a function of $|x|$ then implies
\[
 |D_p(x,y)|^2(q_x+q_y)
 \le p^2(x^{2p-2}q_x+y^{2p-2}q_y).
\]
Spectral summation and $\sum_i(tB_i/R)^2\preceq\xi_tI$ bound the
Dirichlet energy by $p^2\xi_tJ_{p-1}$. Thus
\[
 J_p\le(\delta_t+p^2z_t)J_{p-1}.
\]
All tests have finite weighted energy by Section~\ref{sec:regularity}.

Write $M_j=\E_\mu\tr Y_t^{2j}$, so $J_j=M_j+J_{j+1}$.
If $d_P=1-\delta_1-P^2z_1>0$, then uniformly in $t\le1$,
\[
 J_{P-1}\le M_{P-1}/d_P,\qquad
 J_2\le\nlsum_{j=2}^{P-2}M_j+M_{P-1}/d_P.
\]
Use the tilted moment bound \eqref{eq:tiltmoments} to bound each $M_j$. The normalizer satisfies
\[
 -\frac1d\frac d{dt}\log Z_t
 =\frac1{dt}\E_\mu\{\beta\tr Y_t^2+2(1+\beta^{-1})\tr Y_t^4Q\}.
\]
Integrating each moment term yields
$-d^{-1}\log Z_1\le\beta\eta/2+(1+\beta^{-1})B_P(R)$.
Since the tilt stays fixed during the integration, minimizing
afterwards in $\beta>0$ gives \eqref{eq:momententropy}.
\end{proof}

\subsection{A logarithmic barrier with a flat interior}\label{sec:wall}
The large-radius bound tilts Gaussian measure by a logarithmic barrier
that vanishes on $[-a,a]$ and agrees with $-\log(1-x)$ up to a linear
term near $x=1$. Vanishing on the interior is the point: the derivative
energy in Section~\ref{app:flat} is then supported on eigenvalues
beyond $b<a$, whose expected number decays like a Gaussian tail. This
subsection constructs the barrier and bounds the curvature of the
resolvent weight it produces.
Fix $a\in(0,1)$ and set $L=(1-a)^{-1}$. Define
\[
 h_a(x)=\begin{cases}
 0,&x\le a,\\
 -\log\bigl((1-x)/(1-a)\bigr)-L(x-a),&a<x<1,
 \end{cases}
 \qquad v_a(x)=h_a(x)+h_a(-x).
\]
On $(-1,1)$, $h_a$ and $v_a$ are convex and nonnegative, and
\[
 h_a'(x)=\bigl((1-x)^{-1}-L\bigr)_+.
\]
The derivative is continuous. Smooth approximations, specified in
Section~\ref{sec:regularity}, justify the curvature computations at its
change of formula.

Let $Y=\sum_i g_iD_i$ with $\sum_iD_i^2\preceq\xi I$, and on
$\|Y\|<1$ put
\[
 K=(I-Y)^{-1},\qquad E_i=K^{1/2}D_iK^{1/2}.
\]
In a spectral basis of $Y$, write $r(x)=(1-x)^{-1}$ and define
\[
 u_a(x)=\sqrt{\min\{r(x),L\}},\quad
 C_i=u_a(Y)D_iu_a(Y),\quad U_i=E_i-C_i.
\]
Let $\Gamma_C=[\tr C_iC_j]$ and $\Gamma_U=[\tr U_iU_j]$.

\begin{lemma}[Curvature of the clipped resolvent]\label{lem:clipped}
With $\mathcal H_a$ the coefficient Hessian of $\tr h_a(Y)$,
\begin{equation*}
 \Gamma_U\preceq\mathcal H_a,\qquad
 \Gamma_C\preceq L^2[\tr D_iD_j],\qquad
 \nlsum_iC_i^2\preceq L^2\xi I.
\end{equation*}
Consequently, for every $\beta>0$, the Gaussian tilt
\begin{equation}\label{eq:flatpotential}
 V(Y)=\frac{\beta L^2}{2}\tr Y^2+
              (1+\beta^{-1})\tr v_a(Y)
\end{equation}
has resolvent matrix weight $pK$ with curvature at least $1-L^2\xi$
in~\eqref{eq:WP}.
\end{lemma}
\begin{proof}
In a spectral basis, the multiplier of $D_{ab}$ in $U_i$ is
\[
 u(x,y)=\sqrt{r(x)r(y)}-u_a(x)u_a(y).
\]
It suffices to prove $u(x,y)^2\le h_a'[x,y]$, with the divided difference
interpreted as a derivative on the diagonal. If $x,y\le a$, the left
side is zero. If $x,y>a$, then
\[
 u(x,y)^2=(\sqrt{r(x)r(y)}-L)^2\le r(x)r(y)=h_a'[x,y].
\]
If $x>a\ge y$, division of the desired inequality by its positive
right side leaves
\[
 r(y)(x-y)\frac{\sqrt{r(x)}-\sqrt L}
                    {\sqrt{r(x)}+\sqrt L}\le1.
\]
Both factors on the left are in $[0,1]$: in particular
$r(y)(x-y)=(x-y)/(1-y)\le1$. This factor bound proves the first Gram inequality by
the spectral Hessian formula. The second follows because every entry
multiplier in $C_i$ is at most $L$. Finally,
\[
 \nlsum_iC_i^2=u_a(Y)\nlsum_iD_iu_a(Y)^2D_iu_a(Y)
 \preceq L u_a(Y)\Bigl(\nlsum_iD_i^2\Bigr)u_a(Y)
 \preceq L^2\xi I.
\]

Expand $E_i=C_i+U_i$. The block inequalities~\eqref{eq:block} and
\eqref{eq:mixed}, and the last block inequality in Section~\ref{sec:block} give
\[
 [E_jE_i]_{ij}\preceq L^2\xi I+
 \beta\Gamma_C\otimes I+(1+\beta^{-1})\Gamma_U\otimes I
 \preceq L^2\xi I+
 \beta L^2[\tr D_iD_j]\otimes I+
 (1+\beta^{-1})\mathcal H_a\otimes I.
\]
For the weight $pK$, the normalized block curvature is
\[
 [\delta_{ij}I+\partial_{ij}V\,I-E_jE_i]_{ij}.
\]
The Hessian of~\eqref{eq:flatpotential} absorbs the last two terms in
the preceding bound. The Hessian of $\tr h_a(-Y)$ is additional and
nonnegative. The remaining curvature is at least $1-L^2\xi$.
\end{proof}

\subsection{An exponential small-ball bound}\label{app:flat}
The preceding determinant estimates give polynomial decay in $R$.
For the barrier of Section~\ref{sec:wall}, the derivative energy can
instead be bounded by the expected number of eigenvalues beyond $b$.
The Gaussian tail estimate then gives exponential decay.
Fix $0<b<a<1$ and put $L=(1-a)^{-1}$ and $w=a-b$. For $R$ with
$R^2>L^2+4$, set
\[
 z=\frac1{R^2-L^2},\quad\delta=\ell(z)-1,\quad
 C_{a,b}(R)=
 \frac{3+2z/((1-a^2)w^2)}{1-3\delta/2-2z/(1-b)^2}.
\]
The expression is used only when its denominator is positive.
\begin{prop}[Exponential bound for the negative log probability]\label{prop:flat}
If $bR\ge4$ and the preceding conditions hold, define
\[
 A_R=\frac{L^2}{2R^2},\qquad
 B_R=\frac{3C_{a,b}(R)}{b^2R^2}e^{-b^2R^2/2}.
\]
Then
\begin{equation}\label{eq:flatnew}
 N_X(R)\le2\sqrt{A_RB_R}+B_R.
\end{equation}
\end{prop}
Behind Proposition~\ref{prop:flat} is a bound on the derivative energy
of a spectral ramp, obtained by treating the eigenvalues beyond $a$ and
those in the transition band $(b,a)$ separately. Let
$Y=\sum_ig_iD_i$ with $\sum_iD_i^2\preceq\xi I$, let $\mu$ be the
Gaussian tilt~\eqref{eq:flatpotential} of Lemma~\ref{lem:clipped},
and let $F=\min\{I,(|Y|-bI)_+/w\}$ and $Q=(I-Y^2)^{-1}$. Then
\begin{equation}\label{eq:newderivative}
 \E_\mu\nlsum_i\tr[(\partial_iF)(I-Y)^{-1}(\partial_iF)]
 \le\frac{2\xi}{(1-b)^2}\E_\mu\tr(FQF)
 +\frac{2\xi}{(1-a^2)w^2}\E_\mu\tr\ind_{\{|Y|>b\}}.
\end{equation}
The coefficient of the first term depends on $1-b$, not the much smaller
transition width $a-b$.

\begin{proof}[Proof of \eqref{eq:newderivative} and Proposition~\ref{prop:flat}]
Fix $a,b,L,w$ as in Proposition~\ref{prop:flat}, and use the tilt
\eqref{eq:flatpotential} at $Y_t=tX/R$. Its curvature is $1-L^2\xi_t$,
where $\xi_t=t^2/R^2$. As in Proposition~\ref{prop:det}, the inverse-weight
test and continuation from $S_0=I$ give
\[
 I\preceq S_t=\E_{\mu_t}(I-Y_t)^{-1}=\E_{\mu_t}Q_t
 \preceq\ell(z_t)I,\quad
 z_t=\frac{\xi_t}{1-L^2\xi_t}.
\]
The condition $R^2>L^2+4$ ensures $z_t<1/4$.
Let $s(x)=\min\{1,(|x|-b)_+/w\}$, $F=s(Y_t)$, and
\[
 \mathcal A_t=\E_{\mu_t}\tr(FQ_tF),\qquad
 P_t=\E_{\mu_t}\tr\ind_{\{|Y_t|>b\}},\qquad
 \delta_t=\ell(z_t)-1.
\]
The weighted mean term is at most $3P_t+(3/2)\delta_t\mathcal A_t$.
Indeed, split $\E K_tF=\E F+\E(K_t-I)F$ and use
$\|u+v\|^2\le3\|u\|^2+(3/2)\|v\|^2$. The first squared norm is at
most $P_t$, and weighted Cauchy--Schwarz with the exact identity
\[
 \E(K_t-I)K_t^{-1}(K_t-I)=S_t-I
\]
bounds the second by $\delta_t\mathcal A_t$.

To prove \eqref{eq:newderivative}, symmetrize the derivative energy using
evenness and work in a spectral basis. For an unordered pair of distinct
indices its coefficient is $s[x,y]^2(q_x+q_y)$. If both indices have
absolute eigenvalue at least $a$, this coefficient is zero. If precisely one index
is high, put $v=|x|\ge a$. The explicit ramp gives
$|s[x,y]|\le(v-b)^{-1}$ and $q_y\le q_x$. The resolvent term splits as
\begin{equation}\label{eq:remaindersplit}
 \frac{q_v}{(v-b)^2}
 =\frac{q_v}{(1-b)^2}
  +\frac{1+v-2b}{(1+v)(v-b)^2(1-b)^2}.
\end{equation}
The second term decreases in $v$. At $v=a$, it is
at most $M=((1-a^2)w^2)^{-1}$, since its ratio to $M$ equals
$1-w^2/(1-b)^2\le1$. Consequently the high-index contribution is at
most
\[
 2\xi_t\left\{(1-b)^{-2}\tr_{\{|Y_t|\ge a\}}Q_t
                   +M\,\tr\ind_{\{|Y_t|\ge a\}}\right\}.
\]
For pairs, including diagonal terms, with both eigenvalues in $(-a,a)$, the resolvent is at most
$(1-a^2)^{-1}$ and the ramp Lipschitz constant is $1/w$. Its divided
difference vanishes unless at least one index lies in the transition
band $b<|x|<a$. Their entire contribution is at most
$2\xi_tM\tr\ind_{\{b<|Y_t|<a\}}$.
The two indicator terms partition $\{|Y_t|>b\}$, so their expected
traces sum to $P_t$. Also,
$\tr_{\{|Y_t|\ge a\}}Q_t\le\tr(FQ_tF)$.
Hence \eqref{eq:newderivative} holds. To verify monotonicity of the
remainder in \eqref{eq:remaindersplit}, set $u=v-b$. Its logarithmic
derivative is
\[
 \frac{2b}{(1-b+u)(1+b+u)}-\frac2u<0.
\]

Weighted Poincar\'e therefore yields
\[
 \left(1-\frac32\delta_t-\frac{2z_t}{(1-b)^2}\right)\mathcal A_t
 \le\left(3+\frac{2z_t}{(1-a^2)w^2}\right)P_t.
\]
The denominator stays positive by hypothesis; replacing $z_t,\delta_t$
by their values at one gives $\mathcal A_t\le C_{a,b}(R)P_t$.
This bound holds for each $\beta>0$ and uniformly in $t\le1$.

By the tilted tail bound \eqref{eq:momenttail} and $bR/t\ge4$,
$P_t\le(3/2)d e^{-b^2R^2/(2t^2)}$. Also
$\E_{\mu_t}\tr Y_t^2\le d\xi_t$ and
$xv_a'(x)\le2(1-x^2)^{-1}\ind_{\{|x|>a\}}$.
Differentiation of the normalizer gives
\[
 -\frac1d\frac d{dt}\log Z_t
 \le\frac{\beta L^2t}{R^2}
       +\frac{3(1+\beta^{-1})C_{a,b}(R)}{t}
          e^{-b^2R^2/(2t^2)}.
\]
For $c>0$, $\int_0^1e^{-c/t^2}\,dt/t\le e^{-c}/(2c)$.
Integration hence gives $\beta A_R+(1+\beta^{-1})B_R$.
Optimize at $\beta=\sqrt{B_R/A_R}$ to prove
\eqref{eq:flatnew}. Section~\ref{sec:regularity} justifies the regularity and limiting steps.
\end{proof}

Specializing the parameters makes the large-radius decay explicit.
\begin{theorem}[Exponential small-ball bound]\label{thm:large-norm}
If $V_X\preceq I_d$, then for every $R\ge83/10$,
\begin{equation}\label{eq:cleantail}
 N_X(R)\le
 \frac{160}{R^2}e^{-5329R^2/40000}
 +\frac{507}{R^2}e^{-5329R^2/20000}.
\end{equation}
There is no restriction on $r_X$.
\end{theorem}
For the unbounded range, take $a=4/5$, $b=73/100$: exact arithmetic gives
$C_{a,b}(R)\le90$ for $R\ge83/10$, and then rounds the two coefficients
to 160 and 507. For the compact range we use
$a=77/100$, $b=7/10$ and retain the unrounded formula.

\subsection{Regularity and boundary limits}\label{sec:regularity}
For barriers, choose a smooth nonnegative probability density
$\rho_\epsilon$ supported in $(a-\epsilon,a)$ and set
\[
 h_{a,\epsilon}(x)=\int h_z(x)\rho_\epsilon(z)\,dz.
\]
For $z<a$, the function $h_z-h_a$ is convex. Thus the Hessian domination
in Lemma~\ref{lem:clipped}, using the clip threshold $a$ and the same
quadratic coefficient $L^2$, remains valid for the smoothed barrier.
Its derivative is supported on $|x|>a-\epsilon$. Use the ramp with upper
threshold $a-\epsilon$ and lower threshold $b$ in the proof of
Proposition~\ref{prop:flat}. The constants tend to the stated ones, and the
denominator stays positive for sufficiently small
$\epsilon$. Passing to the limit proves the exact formula with
$C_{a,b}(R)$; strict slack in its rounded specializations is retained.

Lipschitz spectral ramps are admissible by smooth approximation on compact
convex subdomains and exhaustion. Their divided-difference formulas hold
almost everywhere. The derived energy inequalities provide a finite
integrable majorant. For each fixed $R$ and positive tilt parameter, the
barrier power is $1+\beta^{-1}>1$, while the weights $(I-Y)^{-1}$ and
$(I-Y^2)^{-1}$ have only first-order poles. Density times weight is
bounded on the spectral domain, with Gaussian decay in coefficient
kernel directions. The same observations justify continuity of the
resolvent mean from $S_0=I$ and differentiation of the normalizer on
compact subintervals of $t>0$ with no boundary contribution. Integrate
first from $\tau>0$ and then let $\tau\downarrow0$. Bounded convergence
gives $Z_\tau\to1$.

For the determinant weight, the product with its first resolvent
is the adjugate expression displayed above and is integrable even though
it need not vanish on the boundary. The curvature criterion imposes no
zero-boundary test condition. Scalar integration by parts below uses the
density itself, which does vanish. Its logarithmic derivative has an
integrable first-order pole, and $-\log\det(I-Y^2)$ is integrable under
the same density. These facts justify the rescaling proof and all its
expectations by exhaustion.

\section{The scalar inequalities at dilation $13/5$}\label{app:completion}
This appendix proves the large-radius tangent bound
\eqref{eq:tailfunctional} and Proposition~\ref{prop:closure}.
\subsection{The tangent bound at large radii}\label{app:tail}
We bound the trace penalty in
\eqref{eq:localization-main} by $1-p_\psi$ and its norm cost by $T(r)$. Let $\psi$ be a finite closed penalty with
$\psi(r)=1$ and $r\ge16/5$. Set $\alpha=999/1000$,
$\rho=(13/5)\alpha$, $b_f=\cstar/(13/5)$,
$a_0(r)=1-H(r)/H(0)$, and $\delta_0=1-e^{-1}$.
For $0\le h\le\alpha r$,
\begin{equation}\label{eq:kernel}
 H(h)-H(r)\ge a_0(r)H(h/b_f).
\end{equation}
The difference vanishes at zero and its derivative has the sign of
$-1+(a_0(r)/b_f)T(h/b_f)/T(h)$. 
The ratio $T(h/b_f)/T(h)$ decreases: its logarithmic derivative is
$1/M(h)-1/(b_fM(h/b_f))<0$, since $M$ decreases and $b_f<1$.
Thus the minimum of the difference is at an endpoint. At $h=\alpha r$,
put $u=\alpha r/b_f$ and use
\[
 H(\alpha r)-H(r)\ge(1-\alpha)rT(r),\qquad
 H(u)\le T(u)/u\le T(r)e^{-(u^2-r^2)/2}/u.
\]
The sufficient inequality
\[
 e^{-((\alpha/b_f)^2-1)r^2/2}
 \le(1-\alpha)(\alpha/b_f)r^2
\]
holds at $r=16/5$ by the interval arithmetic of Section~\ref{app:certificate}, and persists by
monotonicity. Hence \eqref{eq:kernel} holds.

For the positive hinge measure $\nu$ of the tangent-truncated $\widehat{\psi}$,
\[
 \E\widehat{\psi}(b_f|G|)=\int b_fH(h/b_f)\,d\nu(h),\quad
 \E\min\{\psi(|G|),1\}\ge\int(H(h)-H(r))\,d\nu(h).
\]
Together with $1-e^{-x}\ge\delta_0\min\{x,1\}$, this inequality gives
$\E\widehat{\psi}(b_f|G|)\le b_f(1-p_\psi)/(\delta_0a_0(r))$.
Substituting this estimate in the localization bound
\eqref{eq:localization-main} gives
\begin{equation}\label{eq:tailfunctional}
 -d^{-1}\log\mathcal Z_\psi(X;13/5)
 \le N_X(\rho r)+\frac{b_f}{\delta_0a_0(r)}(1-p_\psi).
\end{equation}

To extend the norm bound to the unbounded range, divide the exponential small-ball bound \eqref{eq:cleantail}, at
$R=\rho r$, by
$T_-(r)=c_0r(1+r^2)^{-1}e^{-r^2/2}\le T(r)$.
Each term is a positive constant times
$(1+r^2)r^{-3}e^{-cr^2}$ with $c>0$, because
$(73/100)^2\rho^2>2$. These terms decrease. Therefore the single
endpoint comparison at $r=16/5$ covers the full unbounded range.

\subsection{Verification of the scalar inequalities}\label{app:certificate}
\begin{prop}[Scalar inequalities at dilation $13/5$]\label{prop:closure}
Fix $\kappa=13/5$ and $b_f=\cstar/\kappa=5\sqrt{\pi/2}/13$.
\begin{enumerate}
\item For $0<r\le24/25$, the right-hand side of \eqref{eq:low}, for
one of $R=11/4$ or $R=3$, is at least $q(r)$.
\item For $24/25\le r\le16/5$, the piecewise constant tangent fraction
$\alpha$ in Table~\ref{tab:certificate} satisfies
\eqref{eq:unpriced}--\eqref{eq:priced} with $n=n(\kappa\alpha r)$.
\item For $r\ge16/5$, let $\alpha=999/1000$,
$\rho=\kappa\alpha$, $a_0(r)=1-H(r)/H(0)$, and
$\delta_0=1-e^{-1}$. Then
\[
 N_X(\rho r)\le\frac9{50}T(r),\qquad
 \frac{b_f}{\delta_0a_0(r)}<\frac{77}{100},
\]
and the tangent bound \eqref{eq:tailfunctional} holds.
\end{enumerate}
\end{prop}
\begin{proof}[Proof of Proposition~\ref{prop:closure}]
Let $L_R(r)$ denote the right side of \eqref{eq:low}. For $R=11/4$,
$7/6\le\lambda\le6/5$, $v_R=16/153$, and $\sqrt{v_R}\le1/3$.
At $r=1/2$, the exponent after extracting $\lambda^{-2}(1-v_R)^{-1}$
is $1/2-(26/55)^2(3/2-\lambda)-\sqrt{v_R}\ge1673/18150$.
Using $e^x\ge1+x$ gives
\[
 \frac{L_{11/4}(1/2)}{1/2}
 \ge\frac{52}{55}\frac{1+1673/18150}{(36/25)(137/153)}
 =\frac{4380883}{5470410}>\frac45>c_0.
\]
Since $3/2-\lambda>0$, the ratio $L_{11/4}(r)/r$ decreases.
Together with $q(r)\le c_0r$, this monotonicity proves the first assertion for $r\le1/2$.

On $[1/2,24/25]$, the check
$\max_{R\in\{11/4,3\}}L_R(r_l)>q(r_u)$ on 920 intervals of width
$1/2000$ completes the first assertion. For the middle range, 2,240 radius
intervals and 8,762 terminal hinge rectangles exhaust the domain.
Section~\ref{sec:arithmetic} specifies the outward-rounded integer arithmetic
and transcendental remainders. For the unbounded range,
Appendix~\ref{app:tail} reduces the comparisons to certified endpoints.
\end{proof}

Table~\ref{tab:certificate} lists the tangent fractions used on the middle range.
\begin{table}[ht]
\centering
\begin{tabular}{@{}ccc@{}}\toprule
Radius interval & Tangent fraction $\alpha$ & Terminal rectangles\\\midrule
$[24/25,6/5]$ & $9/10$ & 1366\\
$[6/5,3/2]$ & $93/100$ & 1162\\
$[3/2,9/5]$ & $97/100$ & 900\\
$[9/5,21/10]$ & $197/200$ & 900\\
$[21/10,23/10]$ & $199/200$ & 785\\
$[23/10,5/2]$ & $499/500$ & 800\\
$[5/2,16/5]$ & $999/1000$ & 2849\\\bottomrule
\end{tabular}
\caption{Complete compact partition for the normalized-hinge comparison.}
\label{tab:certificate}
\end{table}

\subsection{Monotonicity behind the enclosures}
The interval arithmetic of Section~\ref{app:certificate} bounds each quantity on a rectangle of radii and hinge
positions by its value at a corner; the following monotonicity
properties justify these corners.
For the normalized hinges write $h=yr$, $0\le y<1$.
The scalar partition $p_{r,yr}$ increases in both $r$ and $y$.
As $r$ increases, the penalty decreases pointwise. For $y$, fix $r$ and put
$s=r-h$. The function $e^{-(t-h)_+/s}$ has Lebesgue integral $r$;
its cumulative integral for $t\ge h$ is
\[
 h+s(1-e^{-(t-h)/s}).
\]
Its derivative in $h$ is $e^{-(t-h)/s}(t-h)/s\ge0$.
Thus its integral against any decreasing density, including the
half-normal density, increases in $h$.

The hinge term $P(r,y)=b_fH(ry/b_f)/(r(1-y))$ decreases in $r$. On any
$y$-interval, its maximum is at an endpoint: under $z=(1-y)^{-1}$,
\[
 P(r,y)=\E\bigl(1+z(b_f|G|/r-1)\bigr)_+,
\]
a convex function of $z$. All available norm bounds decrease in $R$
on their valid domains. For the moment bounds their
denominators increase with $R$, and for the exponential bounds $C_{a,b}(R)$
decreases, so this assertion follows directly from their formulas.

Consequently, for a radius interval $[r_l,r_u]$ and hinge interval
$[y_l,y_u]$, an upper bound on the left side of \eqref{eq:priced} is
\[
 p_{r_u,y_ur_u}\exp\{\max(P(r_l,y_l),P(r_l,y_u))\},
\]
while $\exp(-n(\kappa\alpha r_l))$ is a lower bound for its target.
The condition \eqref{eq:unpriced} is covered by $q(r_u)$. The computation starts with
$[0,\alpha]$ and bisects this hinge interval until the strict enclosure
passes. 
All middle-range radius intervals have width $1/1000$. The final partition is
exhaustive, with a maximum hinge depth of six.

\subsection{Arithmetic and explicit remainders}\label{sec:arithmetic}
The computation uses only integer arithmetic. Every interval has
outward-rounded endpoints on the fixed grid $10^{-55}\mathbb Z$. Products, quotients and square roots use
integer floor, ceiling, and integer square roots. Machin's identity
$\pi=16\arctan(1/5)-4\arctan(1/239)$ is enclosed by alternating Taylor
remainders. Exponentials are reduced to arguments in $[0,1]$, summed
through degree 60 with a geometric upper remainder, then squared back;
negative arguments use reciprocals. The logarithms used are in $[1,2]$
and use the positive $\operatorname{arctanh}$ series with its geometric
remainder.

Gaussian integrals up to argument eight use the integrated alternating
series for $e^{-t^2/2}$ through degree index 200 and the next-term remainder.
For Mills ratios above six, the integral representation
\[
 M(z)=\int_0^\infty e^{-zu-u^2/2}\,du
\]
and the signed Taylor remainder for $e^{-u^2/2}$ give
\[
 \nlsum_{j=0}^{17}\frac{(-1)^j(2j-1)!!}{z^{2j+1}}
 \le M(z)\le
 \nlsum_{j=0}^{16}\frac{(-1)^j(2j-1)!!}{z^{2j+1}}.
\]
These bounds are integrated Taylor remainder inequalities, not an assumption
that the asymptotic series converges. All intermediate roundoff is
outward and included in the final bounds.

The complete computation has 20 groups of checks: four for the sharp
averaged comparison and moment prefactor, two for small penalties, seven
for normalized hinges, and seven for the analytic unbounded tail. The
middle range uses the determinant bound on 480 radius intervals, the
cubic bound on 354, moment orders three through six on 986 in total, and
the exponential bound on 420.

\section{Spectral comparisons and entropy}\label{app:spectral-functions}
The determinant inequality controls symmetric polynomials and Schatten
norms through different scalar comparisons. We derive them and their
limitations, then prove the entropy characterization.

\subsection{Symmetric polynomials}
For a symmetric polynomial $P$ in $d$ variables, write
$P(M)=P(\lambda_1(M),\ldots,\lambda_d(M))$ when $M\succeq0$, and
put $\mathbf1=(1,\ldots,1)$. To apply the determinant inequality,
we bound $P(M)$ below by a power of $\det M$.

\begin{prop}[Symmetric polynomial comparison]\label{prop:symmetric-gsd}
Suppose $X$ satisfies the determinant inequality at dilation $\kappa$.
Let $P$ be a nonzero symmetric homogeneous polynomial of degree
$m\ge1$ with nonnegative coefficients. For every even log-concave
function $f\colon\R\to[0,\infty)$,
\begin{equation}\label{eq:polynomial-gsd}
 \frac{\E P(f(X/\kappa))}{P(\mathbf1)}
 \ge\bigl(\E f(G)^{m/d}\bigr)^d.
\end{equation}
If $m\ge d$, the right side is at least $(\E f(G))^m$.
\end{prop}
\begin{proof}
Write $P(y)=\sum_\alpha c_\alpha y^\alpha$, where
$c_\alpha\ge0$ and $\sum_i\alpha_i=m$. Normalize the coefficients by
$w_\alpha=c_\alpha/P(\mathbf1)$. Symmetry gives
$\sum_\alpha w_\alpha\alpha_i=m/d$ for every $i$. Weighted
arithmetic--geometric mean therefore yields, for $y_i>0$,
\begin{equation}\label{eq:polynomial-geometric}
 \frac{P(y)}{P(\mathbf1)}
 =\nlsum_\alpha w_\alpha y^\alpha
 \ge\prod_\alpha(y^\alpha)^{w_\alpha}
 =\left(\prod_{i=1}^d y_i\right)^{m/d}.
\end{equation}
Continuity gives the same inequality when some coordinates vanish.
Taking $y_i=f(\lambda_i(X)/\kappa)$ in \eqref{eq:polynomial-geometric} and applying the determinant
inequality to the even log-concave function $f^{m/d}$ proves
\eqref{eq:polynomial-gsd}. For $m\ge d$, Jensen's inequality gives
$\E f(G)^{m/d}\ge(\E f(G))^{m/d}$.
\end{proof}

The choice $P=e_k$ gives
$\E e_k(f(X/\kappa))/\binom dk\ge(\E f(G)^{k/d})^d$ for $1\le k\le d$. The proposition
also includes the complete homogeneous symmetric polynomials and
products of elementary symmetric polynomials. For a general $P$, the quantity
$P(\mathbf1)(\E f(G))^m=P(\E f(G),\ldots,\E f(G))$ need not equal
$\E P(f(G_1),\ldots,f(G_d))$ for independent $G_i$: repeated powers
in a monomial involve higher scalar moments.

For elementary symmetric polynomials, the independent scalar benchmark
is $\binom dk(\E f(G))^k$. If the coefficients commute and
$V_X\preceq I_d$, applying the commuting case (Theorem~\ref{thm:commuting}) to each
$k\times k$ diagonal subseries in a simultaneous eigenbasis and
summing gives this benchmark at dilation one. For general coefficients it fails: the two-Pauli
series of Theorem~\ref{thm:pauli} has both absolute eigenvalues equal
to $\sqrt{g_1^2+g_2^2}/\sqrt2$. Thus, for
$f_a=\ind_{[-a,a]}$ and every fixed finite $\kappa>0$,
\[
 \frac12\E e_1(f_a(X/\kappa))
 =1-e^{-\kappa^2a^2}\sim\kappa^2a^2,
 \qquad \E f_a(G)\sim\sqrt{2/\pi}\,a.
\]
The different powers of $a$ rule out that benchmark as $a\downarrow0$.

\subsection{Norms and their Laplace transforms}
Power penalties control the Schatten norms
$\|A\|_{S_p}=(\tr|A|^p)^{1/p}$, for $1\le p<\infty$.

\begin{prop}[Schatten norm comparison]\label{prop:schatten-gsd}
If $X$ satisfies the determinant inequality at dilation $\kappa$,
then for $1\le p<\infty$ and $t\ge0$,
\begin{equation}\label{eq:schatten-laplace}
 \E e^{-t\|X/\kappa\|_{S_p}^p}
 \ge\bigl(\E e^{-t|G|^p}\bigr)^d
 =\E e^{-t\|(G_1,\ldots,G_d)\|_p^p},
\end{equation}
where the $G_i$ are independent standard Gaussians. In particular,
for $a>0$,
\begin{equation*}
 \Pp(\|X\|_{S_p}\le\kappa a)
 \ge\sup_{t>0}
 \frac{\bigl[(\E e^{-t|G|^p})^d-e^{-ta^p}\bigr]_+}
      {1-e^{-ta^p}}.
\end{equation*}
\end{prop}
\begin{proof}
Apply the determinant inequality to $f(x)=e^{-t|x|^p}$.
For nonnegative $T$ and $u,t>0$,
\[
 \E e^{-tT}\le\Pp(T\le u)+e^{-tu}\Pp(T>u).
\]
Apply this bound with $T=\|X/\kappa\|_{S_p}^p$ and $u=a^p$, use
\eqref{eq:schatten-laplace}, and optimize over $t$.
\end{proof}

The case $p=1$ concerns the nuclear norm; $p=2$ concerns the
Frobenius norm. Theorem~\ref{thm:quadratic} gives the latter comparison
at $\kappa=1$ when $V_X\preceq I_d$ and $r_X\le d$.

The Laplace-transform bound does not imply small-ball domination
by the corresponding scalar norm at every radius. For example,
$X=gI_d$ satisfies the determinant inequality at dilation one,
but $\|X\|_{S_2}=\sqrt d\,|g|$. Gaussian tail asymptotics give
\[
 \lim_{a\to\infty}\frac1{a^2}
 \log\Pp(\|X/\kappa\|_{S_2}>a)=-\frac{\kappa^2}{2d},
 \qquad
 \lim_{a\to\infty}\frac1{a^2}
 \log\Pp(\|(G_1,\ldots,G_d)\|_2>a)=-\frac12.
\]
Hence a comparison of these small-ball probabilities at every radius
would require $\kappa\ge\sqrt d$. A dilation independent of $d$
cannot give that comparison for all unitarily invariant norms.

A unitarily invariant norm $N$ depends only on singular values and
satisfies $N(A)\le N(I_d)\|A\|$. Thus, if $X$ satisfies the
determinant inequality at dilation $\kappa$, then
\begin{equation*}
 \Pp\bigl(N(X)\le\kappa aN(I_d)\bigr)
 \ge\Pp(|G|\le a)^d,\qquad a>0.
\end{equation*}

\subsection{Proof of the entropy characterization}\label{app:connections}
To complete Theorem~\ref{prop:entropy-gsd}, we construct a coefficient
law that satisfies all hinge constraints at the required entropy cost.
Compactness will enforce these constraints simultaneously and give
attainment of the infimum.

\begin{proof}[Completion of the proof of Theorem~\ref{prop:entropy-gsd}]
First, the Gibbs variational identity \eqref{eq:gibbs-connections} follows by subtracting its left
side from the expression in braces: when the integral is positive,
the difference is the relative entropy to the normalized tilt
$e^{-W}\mu$. The tilt attains the infimum, since $We^{-W}\le1/e$.
If the integral is zero, both sides are infinite.

We will use compactness of entropy sublevel sets. To see tightness,
the entropy inequality gives
\[
 a\int |x|^2\,d\nu
 \le D(\nu\Vert\gamma_m)+\log\int e^{a|x|^2}\,d\gamma_m
 \qquad(0<a<1/2).
\]
This inequality follows from Jensen's inequality after an exponential
change of measure, first for truncated squared norms and then by
monotone convergence. Relative entropy is lower semicontinuous, so
its sublevel sets are weakly compact. The same bound holds for
$\eta$ relative to the law $\gamma_+$ of $|G|$. In particular, finite
Gaussian relative entropy ensures finite second moments, so the
constraint $\sigma_{\nu,\kappa}\preceq_{\mathrm{icx}}\eta$ is well defined
for all such laws.

For $D(\eta\Vert\gamma_+)<\infty$, absolute continuity and the
moment bound give $\bar t=\int t\,d\eta(t)\in(0,\infty)$. The event
$E=\{x:\|X(x)\|\le\kappa\bar t\}$ contains a neighborhood of the origin,
so $\nu=\gamma_m(\cdot\mid E)$ has relative entropy
$-\log\gamma_m(E)<\infty$.
Its average absolute spectral law is supported on $[0,\bar t]$, so
monotonicity and Jensen give
$\int h\,d\sigma_{\nu,\kappa}\le h(\bar t)\le\int h\,d\eta$ for every
finite convex nondecreasing $h$. Thus the infimum in
\eqref{eq:entropy-cost} is finite. A minimizing sequence has a weakly
convergent subsequence in an entropy sublevel set. Lower semicontinuity
of the hinge integrals preserves feasibility, and lower semicontinuity
of relative entropy gives attainment.

In the increasing convex order it suffices to test the hinges
$h_t(u)=(u-t)_+$, $t\ge0$.
Assume the determinant inequality at dilation $\kappa$ and fix $\eta$ with $D(\eta\Vert\gamma_+)<\infty$. Put
$C=dD(\eta\Vert\gamma_+)$. For a finite collection of hinges
$h_{t_1},\ldots,h_{t_n}$, let
\[
 S_j(x)=\tr h_{t_j}(|X(x)|/\kappa),\qquad
 b_j=d\int h_{t_j}\,d\eta.
\]
We first find one law with entropy at most $C$ and
$\int S_j\,d\nu\le b_j$ for every $j$. Consider the upward closed
convex set of vectors $(u,v_1,\ldots,v_n)$ for which some law $\nu$
satisfies $D(\nu\Vert\gamma_m)\le u$ and
$\int S_j\,d\nu\le v_j$. This set is closed: a bounded entropy
sequence is tight, relative entropy is lower semicontinuous, and each
$S_j$ is continuous and nonnegative, so its integral is weakly
lower semicontinuous.

In the following separation argument, the laws $\nu$ have finite entropy.
If $(C,b_1,\ldots,b_n)$ lay outside this set, strict separation would
give nonnegative coefficients $a_0,a_1,\ldots,a_n$, not all zero,
such that
\[
 \inf_\nu\left\{a_0D(\nu\Vert\gamma_m)
                   +\nlsum_j a_j\int S_j\,d\nu\right\}
 >a_0C+\nlsum_j a_jb_j.
\]
For $a_0>0$, divide by $a_0$ and apply
\eqref{eq:gibbs-connections} and the determinant inequality with
$\psi=\sum_j(a_j/a_0)h_{t_j}$. They bound the infimum by
\[
 -d\log\int e^{-\psi}\,d\gamma_+
 \le dD(\eta\Vert\gamma_+)+d\int\psi\,d\eta,
\]
contradicting separation. If $a_0=0$, replace it by a sufficiently
small positive number. Nonnegativity of relative entropy preserves
the strict gap, and the same argument applies.

On the compact entropy sublevel set
$\{\nu:D(\nu\Vert\gamma_m)\le C\}$, the closed constraints
$\int S_j\,d\nu\le b_j$ have the finite intersection property
by the preceding argument.
Hence one law satisfies every hinge constraint with rational $t\ge0$.
The inequality $|h_t-h_s|\le|t-s|$ extends the constraints to all
$t\ge0$, giving a feasible law of entropy at most $C$. The moment bound above
ensures that both spectral and scalar first moments are finite.

\end{proof}

For interval indicators, take $\eta$ to be $\gamma_+$ conditioned
on $[0,a]$, where $a>0$. Its entropy is $-\log q(a)$, and the hinge
$h_a$ forces every feasible $\nu$ to be supported on
$E_a=\{x:\|X(x)\|\le\kappa a\}$.
The least relative entropy among all laws supported on $E_a$ is
$-\log\gamma_m(E_a)$, attained by conditioning. Hence
\[
 -\log\gamma_m(E_a)\le\mathcal I_{X,\kappa}(\eta)
 \le-d\log q(a),
\]
which recovers the small-ball bound. The support constraint
alone may be weaker than the order constraint $\sigma_{\nu,\kappa}\preceq_{\mathrm{icx}}\eta$ on the average absolute spectral law.

\section{The conjectured dilation}\label{app:endpoint}
This appendix proves Theorem~\ref{thm:endpoint} and the conjectured
dilation under an ellipsoidal norm bound
(Theorem~\ref{thm:ellipsoid-endpoint}), applies the latter to the
anticommuting family at large order, and collects the exact cases that
support Conjecture~\ref{conj:optimal-gsd}: commuting coefficients,
quadratic penalties, and the two-Pauli matrix Gaussian series.
\subsection{Proof of Theorem~\ref{thm:endpoint}}\label{app:endpoint-calculus}
A Gaussian change of covariance reduces the linear--quadratic comparison
to the following scalar inequality.

For $s>0$, define
\[
 D(s)=\frac{s^2-1-2\log s}{2},\qquad
 h(a)=-\log\E e^{-a|G|},\qquad c_0=\sqrt{2/\pi}.
\]
The number $D(s)$ is the relative entropy per coordinate of
$N(0,s^2I)$ with respect to standard Gaussian measure.
\begin{lemma}[A scalar Gaussian variational comparison]\label{lem:variational}
For $0<\theta\le\theta_*=1/(\pi-2)$ and $a\ge0$,
\begin{equation}\label{eq:scalar-variational}
 H_\theta(a):=\inf_{s>0}\{\theta D(s)+a c_0s\}\le h(a).
\end{equation}
The constant $\theta_*$ is the largest value of $\theta$ for which
this scalar inequality holds for every $a\ge0$.
\end{lemma}
Section~\ref{sec:scalar-endpoint} proves the lemma by comparing the
derivatives of $h$ and $H_{\theta_*}$ through a Riccati equation; the
optimality of $\theta_*$ is a second-order condition at $a=0$.

\begin{proof}[Proof of Theorem~\ref{thm:endpoint}]
Remove the kernel of the coefficient map, and put $m=r_X$ and
$\theta=m/d$. The case $X=0$ is immediate. Since $\tr V_X\le d$,
\[
 \E\tr|X|\le\sqrt{d\,\E\tr X^2}\le d,
 \qquad \E\tr X^2\le d.
\]
Use $N(0,s^2I_m)$ as the trial law $\xi$ in the Gibbs variational
identity \eqref{eq:gibbs-connections}. As $\cstar^{-1}=c_0$, it gives
\begin{equation*}
 -d^{-1}\log\mathcal Z_{at+bt^2}(X;\cstar)
 \le\inf_{s>0}\{\theta D(s)+a c_0s+b c_0^2s^2\}.
\end{equation*}
Set $w=1+2bc_0^2/\theta$ and $v=1+2b$. Substituting $u=s\sqrt w$
shows that the right-hand side is
\[
 \frac\theta2\log w+H_\theta(a/\sqrt w)
 \le\frac\theta2\log w+h(a/\sqrt w).
\]
On the scalar side, Gaussian rescaling gives the exact identity
\begin{equation}\label{eq:scalar-ab}
 -\log\E e^{-a|G|-bG^2}
 =\frac12\log v+h(a/\sqrt v).
\end{equation}

Two elementary facts compare these expressions. First,
$xh'(x)\le1$ for $x\ge0$: under the half-normal tilt by $e^{-x|G|}$,
integration by parts gives
$1=\E_xG^2+x\E_x|G|$.
Therefore
\[
 h(c x)-h(x)\le\log c\qquad(c\ge1).
\]
Second, $t\log(1+z/t)$ increases with $t>0$ for $z\ge0$.
If $w\ge v$, monotonicity of $h$ and $\theta\le1$ imply
\[
 \theta\log w\le\log(1+2bc_0^2)\le\log v,
 \qquad h(a/\sqrt w)\le h(a/\sqrt v).
\]
If $w<v$, then
\[
 h(a/\sqrt w)-h(a/\sqrt v)\le\tfrac12\log(v/w),
\]
so the excess over \eqref{eq:scalar-ab} is at most
$(\theta-1)\log w/2\le0$. Hence \eqref{eq:endpoint} holds.

For sharpness, use the anticommuting families from
Section~\ref{sec:sharp-proof}. They satisfy $m/d\to0$ and
$d^{-1}\E\tr|X|\to1$. The linear penalties with strength tending to zero
force $\kappa\ge1/\E|G|=\cstar$.
\end{proof}
\subsection{The scalar variational comparison}\label{sec:scalar-endpoint}
We prove Lemma~\ref{lem:variational} by comparing derivatives.

Let $\sigma=c_0^2=2/\pi$, $\beta=2(1-\sigma)$, and
$\theta_* =\sigma/\beta=1/(\pi-2)$. Since $D(s)\ge0$,
$H_\theta(a)\le H_{\theta_*}(a)$ whenever $\theta\le\theta_*$.
It suffices to treat $\theta=\theta_*$.

Recall the Mills ratio $M$ of Section~\ref{sec:sharp-proof} in integral
form, and put $m=h'$:
\[
 M(a)=\int_0^\infty e^{-at-t^2/2}\,dt,
 \qquad m(a)=h'(a)=\frac1{M(a)}-a.
\]
The measure proportional to $e^{-at-t^2/2}\,dt$ is the half-normal law
tilted by $e^{-a|G|}$. Thus $m(a)>0$, $m(0)=c_0$, and
$m'(a)=-\Var_a(|G|)\le0$. Integrating a derivative gives
$M'(a)=aM(a)-1$, so
\begin{equation}\label{eq:mean-riccati}
 m'(a)=a m(a)+m(a)^2-1.
\end{equation}

The objective defining $H_{\theta_*}$ is strictly convex in $s>0$ and
has a unique minimizer. By its first-order equation and the envelope
identity, $\ell(a):=H_{\theta_*}'(a)$ is the positive root of
\begin{equation}\label{eq:root-ode}
 \ell(a)^2+\beta a\ell(a)-\sigma=0,
 \qquad \ell(0)=c_0,
 \qquad \ell'(a)=-\frac{\beta\ell(a)^2}{\ell(a)^2+\sigma}.
\end{equation}
Since $m$ solves the Riccati equation \eqref{eq:mean-riccati}, we
compare $\ell$ with $m$ through that equation: the residual below
measures the failure of $\ell$ to solve it, and its sign pattern,
with an integrating factor, gives $m\ge\ell$.
Put $w=\ell(a)^2/\sigma$. As $a$ increases from zero to infinity,
$w$ decreases continuously from one to zero. The Riccati residual of
$\ell$ is
\begin{align}\label{eq:residual-factor}
 \mathcal R(a)
 &:=\ell'(a)-a\ell(a)-\ell(a)^2+1\notag\\
 &=\frac{(w-1)\{\sigma(2\sigma-1)w+3\sigma-2\}}
 {2(1-\sigma)(1+w)}.
\end{align}
To obtain it, substitute
$a\ell=(\sigma-\ell^2)/\beta$ into \eqref{eq:root-ode} and clear
the positive denominator.

The elementary bounds $3<\pi<22/7$ imply
$7/11<\sigma<2/3$. Therefore
$\sigma(2\sigma-1)>0$, $3\sigma-2<0$, and
$\sigma(2\sigma-1)+3\sigma-2=2(\sigma^2+\sigma-1)>0$.
There is exactly one $a_0>0$ at which the braces in
\eqref{eq:residual-factor} vanish. Consequently
\[
 \mathcal R(a)<0\quad(0<a<a_0),\qquad
 \mathcal R(a)>0\quad(a>a_0).
\]
Let $\Delta=m-\ell$ and define
\[
 J(a)=\exp\left\{-\int_0^a[t+m(t)+\ell(t)]\,dt\right\}.
\]
Equations \eqref{eq:mean-riccati}--\eqref{eq:root-ode} give
$(J\Delta)'=-J\mathcal R$ and $\Delta(0)=0$.
On $[0,a_0]$, integration from zero shows $J\Delta\ge0$.
On $[a_0,\infty)$, integrate from infinity instead:
\[
 J(a)\Delta(a)=\int_a^\infty J(t)\mathcal R(t)\,dt\ge0.
\]
The endpoint is justified because $0<m,\ell\le c_0$ and
$J(a)\le e^{-a^2/2}$, so $J(a)\Delta(a)\to0$.
Thus $h'(a)\ge H_{\theta_*}'(a)$ for every $a\ge0$.
Both functions vanish at zero, proving \eqref{eq:scalar-variational}.

For the optimality of the scalar threshold, Taylor expansion at zero gives
\[
 h(a)=c_0a-\frac{1-c_0^2}{2}a^2+O(a^3),\qquad
 H_\theta(a)=c_0a-\frac{c_0^2}{4\theta}a^2+O(a^3).
\]
If $H_\theta\le h$ for all small positive $a$, then
$\theta\le c_0^2/[2(1-c_0^2)]=\theta_*$. This bound on $\theta$ is an obstruction to the
scalar variational estimate with only its stated first-moment bound; it is not a counterexample to the determinant inequality at the
conjectured dilation when $r_X=d$.

\subsection{All functions under an ellipsoidal norm bound}\label{sec:ellipsoid-endpoint}
An ellipsoidal bound on the operator norm lets us compare the trace
penalty with scalar penalties of Gaussian projections even when the
absolute eigenvalues differ.

\begin{theorem}[The conjectured dilation under an ellipsoidal bound]
\label{thm:ellipsoid-endpoint}
Let $X$ be a matrix Gaussian series. Suppose that a positive
definite matrix $Q$ satisfies
\begin{equation}\label{eq:ellipsoid-envelope}
 \|X(x)\|\le\sqrt{x^{\mathsf T}Qx}\quad(\text{every }x),
 \qquad \tr Q\le1.
\end{equation}
For a standard Gaussian vector $z$ of the same dimension as $x$, put
\[
 m_Q=\E\sqrt{z^{\mathsf T}Qz},\qquad
 \delta_Q=\frac{\sqrt{\lambda_{\min}(Q)}}{\cstar}
                  \left(\frac1{m_Q}-1\right)>0.
\]
If $d>16\delta_Q^{-2}$, then $X$ satisfies the determinant inequality
at dilation $\cstar$: for every even log-concave function $f$,
\[
 \E\det f(X)\ge(\E f(\cstar G))^d.
\]
\end{theorem}
The ellipsoidal bound \eqref{eq:ellipsoid-envelope} already implies $V_X\preceq I_d$: since
$B_i=X(e_i)$, one has $B_i^2\preceq Q_{ii}I_d$, hence
$V_X\preceq(\tr Q)I_d\preceq I_d$.

The proof starts by choosing unit vectors $u_1,\ldots,u_d$ such that
\begin{equation}\label{eq:ellipsoid-projections}
 \frac1d\nlsum_{j=1}^d|\langle u_j,x\rangle|
 \ge \frac{\sqrt{x^{\mathsf T}Qx}}{\cstar}
 \qquad(\text{every }x).
\end{equation}
The strict inequality $m_Q<1$ provides the margin
needed to approximate a spherical average by $d$ projections.
The following sampling estimate does so for any distribution of
directions; it uses only that each direction has unit norm.
\begin{lemma}\label{lem:projection-sampling}
Let $\rho$ be a probability measure on the unit sphere in $\R^r$.
For every integer $d\ge1$, there are unit vectors $u_1,\ldots,u_d$
such that
\[
 \sup_{\|x\|_2\le1}
 \left|\frac1d\nlsum_{j=1}^d|\langle u_j,x\rangle|
        -\int|\langle u,x\rangle|\,d\rho(u)\right|
 \le\frac4{\sqrt d}.
\]
\end{lemma}
\begin{proof}
Let $U_1,\ldots,U_d$ be independent with law $\rho$, and let
$\varepsilon_1,\ldots,\varepsilon_d$ be independent uniform signs.
Write $h_\rho(x)=\int|\langle u,x\rangle|\,d\rho(u)$.
Symmetrization and contraction give
\begin{align*}
 &\E\sup_{\|x\|_2\le1}
 \left|\frac1d\nlsum_j|\langle U_j,x\rangle|-h_\rho(x)\right|\\
 &\qquad\le\frac2d\E\sup_{\|x\|_2\le1}
       \left|\nlsum_j\varepsilon_j|\langle U_j,x\rangle|\right|
 \le\frac4d\E\left\|\nlsum_j\varepsilon_jU_j\right\|_2
 \le\frac4{\sqrt d}.
\end{align*}
The first inequality follows by introducing an independent copy
of the $U_j$, applying Jensen's inequality, and then using the
symmetry of each difference and the triangle inequality.
To verify contraction, for any finite family $(A_t,b_t)$ and any
$1$-Lipschitz function $\phi$ one has
\[
 \frac12\sup_t(A_t+\phi(b_t))+
 \frac12\sup_t(A_t-\phi(b_t))
 \le\frac12\sup_t(A_t+b_t)+\frac12\sup_t(A_t-b_t).
\]
Combine the two suprema on the left into a supremum over $(s,t)$
and use $\phi(b_s)-\phi(b_t)\le|b_s-b_t|$; interchanging $s$ and
$t$ removes the absolute value on the right. Apply this inequality
successively to the signs, with $\phi(t)=|t|$.
The absolute supremum costs at most a factor of two, since the
index set contains $x=0$ and the two signs of the sum have the same
law. Finite subsets dense in the unit ball give the stated bound
by continuity. Finally,
$\E\|\sum_j\varepsilon_jU_j\|_2^2=d$.
Some realization has error at most its expectation, proving the
claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ellipsoid-endpoint}]
We first construct unit vectors satisfying
\eqref{eq:ellipsoid-projections}. Let $v=Q^{1/2}z$ and
define a probability law $\rho$ on the unit sphere by
\[
 \int h(u)\,d\rho(u)
 =\frac1{m_Q}\E\left[\|v\|_2
                   h\!\left(\frac v{\|v\|_2}\right)\right].
\]
Since $\E|G|=1/\cstar$, this law satisfies
\[
 \int|\langle u,x\rangle|\,d\rho(u)
 =\frac{\sqrt{x^{\mathsf T}Qx}}{\cstar m_Q}
 \ge\frac{\sqrt{x^{\mathsf T}Qx}}{\cstar}+\delta_Q\|x\|_2.
\]
Strict Jensen gives $m_Q<\sqrt{\tr Q}\le1$.
Lemma~\ref{lem:projection-sampling} approximates this average uniformly
on the unit ball with error at most $4/\sqrt d<\delta_Q$, since $d>16\delta_Q^{-2}$;
homogeneity gives \eqref{eq:ellipsoid-projections}.

Now normalize $f(0)=1$ and write $f(t)=e^{-\psi(|t|)}$; the zero
function is immediate. The norm bound, \eqref{eq:ellipsoid-projections}, and convexity give
\begin{equation*}
 \tr\psi(|X|/\cstar)
 \le d\psi\!\left(\frac{\sqrt{g^{\mathsf T}Qg}}{\cstar}\right)
 \le\nlsum_{j=1}^d\psi(|\langle u_j,g\rangle|).
\end{equation*}
Each scalar projection is standard Gaussian. Their interval events
are symmetric and convex, so the Gaussian correlation inequality and layer cake give
\[
 \E\det f(X/\cstar)
 \ge\E\prod_{j=1}^d f(\langle u_j,g\rangle)
 \ge(\E f(G))^d.
\]
The inequalities remain valid for extended-valued convex penalties;
Lemma~\ref{lem:weight-closure} handles support-endpoint values.
\end{proof}

\subsection{Radial matrix Gaussian series and compressions}\label{sec:radial-endpoint}
The isotropic case of Theorem~\ref{thm:ellipsoid-endpoint} applies to the
anticommuting family that forces the lower bound $\cstar$.
\begin{prop}[Radial matrix Gaussian series]\label{prop:radial-endpoint}
For an integer $r\ge1$, put
\[
 \delta_r=\frac{\Gamma(r/2)}{\sqrt\pi\,\Gamma((r+1)/2)}
             -\sqrt{\frac2{\pi r}}>0.
\]
Suppose a real symmetric matrix Gaussian series $X$ of order $d$ satisfies
$|X|=(\chi_r/\sqrt r)I_d$, where $\chi_r$ is the Euclidean norm of
its standard Gaussian coefficient vector in $\R^r$.
If $d>16\delta_r^{-2}$, then the determinant inequality holds at $\cstar$
for every even log-concave function. In particular, it holds for all
sufficiently large members of the anticommuting family of order $d=2^r$
in Section~\ref{sec:sharp-proof}, and $\cstar$ is optimal uniformly over those members.
\end{prop}
\begin{proof}
The Gaussian law has full support, so continuity extends the identity
everywhere. Apply Theorem~\ref{thm:ellipsoid-endpoint}
with $Q=I_r/r$.
The radial integral gives
$\E\chi_r=\sqrt2\,\Gamma((r+1)/2)/\Gamma(r/2)$, hence
\[
 \delta_Q=\frac1{\cstar\E\chi_r}-\frac1{\cstar\sqrt r}
 =\delta_r=\frac{\sqrt{2/\pi}}{4r^{3/2}}+O(r^{-5/2}),
\]
where the expansion follows from Stirling's formula. Thus
$16\delta_r^{-2}=O(r^3)<2^r$ for all sufficiently large $r$.
The anticommuting lower bound in Section~\ref{sec:sharp-proof} proves
uniform optimality of $\cstar$.
\end{proof}

Compressions give nonradial examples. Let $C_1,\ldots,C_r$ be
symmetric anticommuting involutions of order $N$, and let
$T\colon\R^d\to\R^N$ be an isometry. The matrix Gaussian series with
\[
 X(x)=T^{\mathsf T}\left(\nlsum_{i=1}^r
                        (Q^{1/2}x)_iC_i\right)T
\]
satisfies \eqref{eq:ellipsoid-envelope}, because the square of the
matrix in parentheses is $(x^{\mathsf T}Qx)I_N$.
Compression need not preserve its equal absolute eigenvalues.
Theorem~\ref{thm:ellipsoid-endpoint} therefore applies to every such compression whose order $d$ exceeds $16\delta_Q^{-2}$.

\subsection{Orthogonal sums and averages of conjugates}\label{sec:orthogonal-sums}
Fixed orthogonal blocks give another way to combine the proved
cases. If matrix Gaussian series $X_\ell$ with common Gaussian coefficients each
satisfy the determinant inequality at dilation $\kappa$, then so does their orthogonal sum
$\bigoplus_\ell X_\ell$, even when the blocks are dependent:
determinants factor over orthogonal blocks, each factor $\det f(X_\ell/\kappa)$ has symmetric convex superlevel sets in the Gaussian coefficients, and the Gaussian correlation inequality bounds the expectation of the product below by the product of the expectations. Averaging orthogonal conjugates then produces further matrix
Gaussian series
without requiring an ellipsoidal bound for their operator norm.
\begin{prop}[Averages of orthogonal conjugates]\label{prop:block-gsd}
If $X$ satisfies the determinant inequality at dilation $\kappa$ and
\[
 \Phi(M)=\nlsum_{j=1}^N p_jO_jMO_j^{\mathsf T},\qquad
 p_j\ge0,\quad \nlsum_jp_j=1,
\]
where the $O_j$ are fixed orthogonal matrices, then $\Phi(X)$ satisfies
the determinant inequality at the same dilation. This operation preserves
$V_X\preceq I_d$ and cannot increase coefficient rank.
\end{prop}
\begin{proof}
Fix a normalized function $f$ and its penalty $\psi$. Convexity and orthogonal invariance of
$M\mapsto\tr\psi(|M|)$ give
\[
 \tr\psi(|\Phi(M)|/\kappa)
 \le\nlsum_jp_j\tr\psi(|O_jMO_j^{\mathsf T}|/\kappa)
 =\tr\psi(|M|/\kappa).
\]
Thus $\det f(\Phi(M)/\kappa)\ge\det f(M/\kappa)$ pointwise. For a symmetric
$B$, writing $M_j=O_jBO_j^{\mathsf T}$ gives
\[
 \Phi(B^2)-\Phi(B)^2
 =\nlsum_jp_j(M_j-\Phi(B))^2\succeq0.
\]
Summing over coefficients yields
$V_{\Phi(X)}\preceq\Phi(V_X)\preceq I_d$ whenever
$V_X\preceq I_d$. Linearity of $\Phi$ proves the rank assertion.
\end{proof}

\subsection{Commuting coefficients and special penalties}\label{sec:special}
The shape of the function and the coefficient geometry permit smaller
dilations than $13/5$.
\begin{theorem}[Commuting coefficients]\label{thm:commuting}
Suppose the $B_i$ commute and $V_X\preceq I_d$. Then $\E\det f(X)\ge(\E f(G))^d$ for every even log-concave function $f$. More generally, any even nonnegative Borel function that is
nonincreasing
on $[0,\infty)$ suffices.
The constant one is optimal uniformly over matrix Gaussian series with
commuting coefficients.
\end{theorem}
\begin{proof}
Simultaneous diagonalization gives coordinates $Z_j=\langle b_j,g\rangle$
with $\|b_j\|_2\le1$. The preimages of the interval superlevel sets of
$f$ are symmetric and convex, including when $b_j=0$.
Gaussian correlation and layer cake give
\[
 \E\prod_{j=1}^d f(Z_j)
 \ge\prod_{j=1}^d\E f(Z_j)
 \ge(\E f(G))^d,
\]
where the last step uses $Z_j\overset{d}=\|b_j\|_2G$ and monotonicity.
The diagonal series $\operatorname{diag}(g_1,\ldots,g_d)$ with
$f(t)=e^{-t^2}$ rules out any dilation below one.
\end{proof}

\begin{theorem}[Exact quadratic scale]\label{thm:quadratic}
Let $r_X\le d$ and put $\tau=d^{-1}\tr V_X$. If $\tau>0$, then
\[
 \E e^{-t\tr X^2/\kappa^2}\ge(\E e^{-tG^2})^d
 \quad\text{for every }t\ge0
\]
holds with $\kappa=\sqrt\tau$. This value is the smallest dilation for which
the displayed inequality holds for every $t\ge0$ for the given matrix Gaussian series.
In particular, $V_X\preceq I_d$ permits $\kappa=1$.
\end{theorem}
\begin{proof}
The Gram matrix $Q=[\tr(B_iB_j)]_{ij}$ has rank $r_X\le d$.
Pad its nonzero eigenvalues with zeros to obtain
$\lambda_1,\ldots,\lambda_d\ge0$, with $\sum_j\lambda_j=d\tau$. The Gaussian quadratic-form identity and
arithmetic--geometric mean give
\[
 \E e^{-t\tr X^2/\kappa^2}
 =\prod_{j=1}^d(1+2t\lambda_j/\kappa^2)^{-1/2}
 \ge(1+2t\tau/\kappa^2)^{-d/2}.
\]
At $\kappa^2=\tau$ this lower bound is the required scalar benchmark. Differentiating
the proposed inequality at $t=0$ shows that any valid dilation
must satisfy $\kappa^2\ge\tau$. If $\tau=0$, then $X=0$ and the displayed inequality is immediate for
every positive dilation.
\end{proof}

\subsection{The real two-Pauli matrix Gaussian series}
The two-Pauli example distinguishes the optimal dilation for even log-concave functions
from the optimal dilation for interval indicators. Comparing a diamond
or square with a disk of the same area gives the upper bounds.
\begin{theorem}[Optimal constants for the real two-Pauli matrix Gaussian series]
\label{thm:pauli}
Let
\[
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 H=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 X=\frac{g_1Z+g_2H}{\sqrt2}.
\]
The smallest dilation valid simultaneously for all even log-concave
functions is $2/\sqrt\pi$. The smallest dilation for all interval indicators is
$\sqrt{2/\pi}$.
\end{theorem}
\begin{proof}
Since $ZH=-HZ$ and $Z^2=H^2=I_2$, we have $|X|=RI_2$, where
$R=\chi_2/\sqrt2$ and $\chi_2=(g_1^2+g_2^2)^{1/2}$.
For the upper bounds, the zero function is immediate; otherwise normalize
$f(0)=1$ and apply Lemma~\ref{lem:weight-closure} to obtain a closed penalty
$\psi$ with $\E\det f(X/\kappa)=\E e^{-2\psi(R/\kappa)}$.

Among planar sets of a fixed finite area, the centered disk has largest
standard Gaussian measure. Indeed, if $A$ and the centered disk $B$ have
equal area, the Gaussian density on $A\setminus B$ is at most its boundary
value on $B$, whereas on $B\setminus A$ it is at least that value.
The two differences have equal area, so $\gamma_2(A)\le\gamma_2(B)$.

To apply this comparison to all functions, put
$S=(|g_1|+|g_2|)/2$ and $c_2=2/\sqrt\pi$.
The diamond $\{|g_1|+|g_2|\le2t\}$ has area $8t^2$, equal to that of
the disk of radius $2\sqrt{2/\pi}\,t=\sqrt2\,c_2t$.
Thus $\Pp(R/c_2\le t)\ge\Pp(S\le t)$ for every $t\ge0$.
Since $e^{-2\psi}$ is nonincreasing, this probability comparison and
convexity of $\psi$ give
\[
 \E e^{-2\psi(R/c_2)}
 \ge\E e^{-2\psi(S)}
 \ge\E e^{-\psi(|g_1|)-\psi(|g_2|)}
 =(\E e^{-\psi(|G|)})^2.
\]
Extended-valued penalties are covered too: their
exponentials are bounded and nonincreasing.

For interval indicators, the square $[-t,t]^2$ has area $4t^2$, equal
to that of the disk of radius $2t/\sqrt\pi$. The disk comparison gives
$\Pp(\chi_2\le2t/\sqrt\pi)\ge q(t)^2$, proving the bound at
$\kappa=\sqrt{2/\pi}$.

For necessity, the density of $R$ is $2r e^{-r^2}$ on $r>0$. For the linear penalty $\psi(t)=at$,
differentiation at $a=0$ forces only
$\kappa\ge\E R/\E|G|=\pi/(2\sqrt2)$.
The stronger restriction comes from large $a$:
\begin{equation}\label{eq:pauliasymptotics}
 \E e^{-2aR/\kappa}\sim\frac{\kappa^2}{2a^2},\qquad
 (\E e^{-a|G|})^2\sim\frac{2}{\pi a^2}
 \quad(a\to\infty).
\end{equation}
Thus $\kappa\ge2/\sqrt\pi$. For an interval indicator of radius $r\downarrow0$,
\[
 \Pp(R\le\kappa r)=1-e^{-\kappa^2r^2}\sim\kappa^2r^2,
 \qquad q(r)^2\sim(2/\pi)r^2,
\]
so $\kappa\ge\sqrt{2/\pi}$.
Each asymptotic follows from rescaling and dominated convergence.
\end{proof}

\end{document}